\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathtools,amssymb,microtype}
\usepackage[letterpaper,textwidth=6.06in,textheight=9.04in,centering,headsep=16pt]{geometry}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,decorations.pathreplacing}
\usepackage[bookmarksnumbered,linktoc=all,hidelinks]{hyperref}
\hypersetup{pdftitle={Linear variance for longest common subsequences of independent fair binary words},
 pdfsubject={Probability and combinatorics of random words},
 pdfkeywords={longest common subsequence, variance, random alignment, mutual information}}
\usepackage{bookmark}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Prob}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\N}{\mathbb N}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\Ham}{\operatorname{Ham}}
\newcommand{\Bin}{\operatorname{Bin}}
\newcommand{\law}{\mathcal L}
\newcommand{\MI}{\operatorname{I}}
\newcommand{\KL}{\operatorname{D}}
\newcommand{\Ent}{\operatorname{H}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\ok}{o_*(1)}
\newcommand{\hstep}{\mathsf H}
\newcommand{\vstep}{\mathsf V}
\newcommand{\dstep}{\mathsf D}
\newcommand{\band}{\mathcal K_\rho}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{\nolinkurl{arXiv:#1}}}
\newcommand{\subhead}[1]{\par\smallskip\noindent\textit{#1.}\enspace\ignorespaces}
\title[Linear variance for the fair binary LCS]{Linear variance for longest common subsequences\\ of independent fair binary words}
\author{Tianle Deng}
\hypersetup{pdfauthor={\authors}}
\newcommand{\authoraffiliation}{National University of Singapore}
\newcommand{\authoremail}{e1156929@u.nus.edu}
\makeatletter
\renewcommand{\@setauthors}{%
  \begin{center}
    \textbf{\authors}\\[3pt]
    {\small\itshape\authoraffiliation}\\
    {\footnotesize\href{mailto:\authoremail}{\texttt{\authoremail}}}
  \end{center}%
}
\makeatother
\date{December 22, 2026}
\subjclass[2020]{Primary 60C05. Secondary 60E15, 60F10, 94A17}
\keywords{Longest common subsequence, random words, variance, optimal alignment, coupling, relative entropy}

\begin{document}
\begin{abstract}
Let \(L_n\) be the length of a longest common subsequence of two
independent uniformly distributed binary words of length \(n\).
We prove that \(\operatorname{Var}(L_n)=\Theta(n)\), establishing
Waterman's conjecture in the fair binary case. In fact, the conditional
expectation of \(L_n\) given either word already has variance of
order \(n\).
\end{abstract}
\maketitle
\markboth{Longest common subsequences of random words}{Linear variance for the fair binary LCS}

\section{Introduction}\label{sec:intro}

Let \((X_i)_{i\ge1}\) and \((Y_i)_{i\ge1}\) be independent
sequences of i.i.d.\ Bernoulli\((1/2)\) random variables. Write \(X=X_1\cdots X_n\) and \(Y=Y_1\cdots Y_n\).
The length \(L_n\) of a longest common subsequence of \(X\) and \(Y\)
is the largest integer \(k\ge0\) for which there exist indices
\[
  1\le i_1<\cdots<i_k\le n,\qquad 1\le j_1<\cdots<j_k\le n
\]
such that \(X_{i_s}=Y_{j_s}\) for every \(1\le s\le k\).
The empty subsequence has length zero. For arbitrary finite words
\(x,y\) we write \(L(x,y)\) for the same maximum with the two index
sequences bounded by \(|x|\) and \(|y|\), respectively. Thus
\(L_n=L(X,Y)\).

Chv\'atal and Sankoff \cite{CS} proved that \(\E L_n/n\) converges.
On the basis of simulations they conjectured that
\(\Var L_n=o(n^{2/3})\) \cite[p.~315]{CS}. A different prediction,
usually called Waterman's conjecture, is that the variance is of
order \(n\) \cite{HI,HMdiag,LM,Waterman}. Steele's inequality
\cite{Steele} gives \(\Var L_n\le n/2\) in the present setting.
For fair letters one can sharpen this to \(n/4\).
In the Walsh expansion of \(F=L_n\) on the \(2n\) independent signs,
simultaneously complementing both words leaves \(F\) unchanged.
Hence all odd degrees vanish. Writing \(F^{(i)}\) for the score after
flipping sign \(i\), we obtain
\[
 2\Var F\le\sum_S |S|\widehat F(S)^2
   =\tfrac14\sum_{i=1}^{2n}\E\bigl(F{-}F^{(i)}\bigr)^2\le n/2 .
\]
The last inequality holds because changing one letter can destroy
at most one match.

We prove the linear lower bound. In fact, fluctuations of the mean
score as a function of the first word alone suffice.

\begin{theorem}\label{thm:main}
There exists an absolute constant \(c>0\) such that
\[
                         \Var L_n\ge cn\qquad(n\ge1).
\]
In fact, for all sufficiently large \(n\),
\[
                     \Var\big(\E[L_n\mid X]\big)\ge cn .
\]
\end{theorem}

By the law of total variance, the second assertion implies the first
for large \(n\). The theorem leaves open whether \(\Var L_n/n\)
converges.

\subsection{Previous work}
Lember and Matzinger \cite[Theorem~2.1]{LM} proved a linear lower
bound for Bernoulli letters with a sufficiently small fixed probability
\(p>0\) of a one. Houdr\'e and Ma \cite{HMa} obtained bounds on
absolute central moments for finite alphabets with a sufficiently
dominant letter. Lember, Matzinger and Torres \cite{LMT} developed a
general method for deriving fluctuation bounds from the effect of a
random modification of the words on the alignment score.

A modification particularly relevant here is the insertion of a long
constant block into one word. Amsalu, Houdr\'e and Matzinger studied
its effect on optimal alignments \cite{AHMmicro} and proved linear
variance for a model with sparse long blocks under assumptions on the
mean LCS curve \cite[Theorem~2.1]{AHMvar}. We use constant blocks
that occur in the original independent sequences. Their length will
be fixed as \(n\) tends to infinity.

Houdr\'e and Matzinger \cite{HMdiag} showed that, in an optimal
alignment, most blocks of a fixed partition of one word are paired
with pieces of comparable lengths in the other. Hauser and Matzinger
\cite{HaM} studied empirical distributions of aligned letter pairs
for almost every scoring function. We will need to control how many
different positions in the second word can correspond to a given
position in the first as the alignment ranges over all nearly optimal
alignments.

\subsection{From a local change to a variance lower bound}\label{sec:strategy}
To detect fluctuations in \(\E[L_n\mid X]\), we seek a statistic of
\(X\) with a sufficiently large covariance with \(L_n\). The number
of ones in \(X\) has covariance zero. Indeed, complementing both
words preserves their joint law and \(L_n\) while reversing the sign
of the centered count. We shall count occurrences of a longer word.

Let \(0^t\) denote the word of \(t\) zeros. Choose \(I\) uniformly
from \(\{0,\ldots,n-t\}\), independently of the words, and write
\(X=AWB\), where \(|A|=I\) and \(|W|=t\). Put \(F_0=L(A0^tB,Y)\).
The key to the variance bound is to show that for some fixed \(t\)
and some \(\alpha>0\),
\begin{equation}\label{eq:loss}
                  \E L_n-\E F_0\ge\alpha t
                  \qquad\text{for all sufficiently large }n .
\end{equation}
Indeed, let \(C_t(X)\) count occurrences of \(0^t\) in \(X\), including
overlaps. At any prescribed position, replacing the block by \(0^t\)
gives exactly the law of \(X\) conditioned on an occurrence there.
Summing over positions gives
\begin{equation}\label{eq:countcov}
 \Cov\big(\E[L_n\mid X],C_t(X)\big)
    =(n-t+1)2^{-t}\big(\E F_0-\E L_n\big).
\end{equation}
Each occurrence indicator is independent of those at distance at
least \(t\), so \(\Var C_t(X)=O_t(n)\). Once \(t\) is fixed,
\eqref{eq:loss} makes the absolute covariance in \eqref{eq:countcov}
of order \(n\). Squaring and dividing by \(\Var C_t(X)\) gives the
desired lower bound by Cauchy--Schwarz. This is why a block of fixed
length, however rare, suffices.

We prove \eqref{eq:loss} by reversing the replacement. Starting with
an optimal alignment of \(A0^tB\) and \(Y\), we put a random word back
in place of the zeros. The problem is to show that the score increases
on average even though the alignment we start with was chosen to suit
the zeros. In particular, it could have reserved for them a very long
piece of \(Y\), or one unusually rich in zeros.

\subsection{Alignments and cuts}\label{sec:grid}
A \emph{cut} of a word \(x\) of length \(m\) is an integer
\(i\in\{0,\ldots,m\}\), the number of letters to its left.
For cuts \(a\le b\), let \(x_{(a,b]}\) be the word formed, in order,
by the letters with indices \(a<r\le b\). This word is empty when
the two cuts coincide.

For words \(x,y\) of lengths \(m,n\), draw \(x\) from left to right
and \(y\) from bottom to top. The vertices of the grid are the pairs
of cuts \((i,j)\), \(0\le i\le m\), \(0\le j\le n\), with \(i\) the
horizontal coordinate. An \emph{alignment} is a path from \((0,0)\)
to \((m,n)\) in this grid. The possible steps from \((i,j)\) and
their endpoints are given below. Only steps within the grid are allowed.
\[
\begin{array}{ccl}
 \hstep & (i+1,j)   & \text{skip }x_{i+1},\\
 \vstep & (i,j+1)   & \text{skip }y_{j+1},\\
 \dstep & (i+1,j+1) & \text{match }x_{i+1}\text{ with }y_{j+1}
                         \text{ if }x_{i+1}=y_{j+1}.
\end{array}
\]
The \emph{score} is the number of diagonal steps. These steps give
a common subsequence, and any common subsequence can be realized by
inserting skips before, between and after its matches. The maximum score is therefore
\(L(x,y)\).

At vertex \((i,j)\) the path has used the first \(i\) letters of \(x\)
and the first \(j\) letters of \(y\), either in matches or in skips.
Choose two vertices \((a,j)\) and \((b,j')\) in path order. Between
them the path uses precisely \(x_{(a,b]}\) and \(y_{(j,j']}\).
We say that it \emph{assigns} the latter piece to the former block.
In particular, the assigned piece includes the letters of \(y\)
skipped between the two vertices. The choice of vertices matters when the path takes vertical
steps at either cut. Figure~\ref{fig:cuts} illustrates this convention.
On an optimal path the intervening score is \(L(x_{(a,b]},y_{(j,j']})\),
since any improvement between the two vertices would improve the
whole path. In particular, if the block is \(0^t\) and its assigned
piece is \(V\), the score there is
\[
                    L(0^t,V)=\min\{t,\#_0(V)\},
\]
where \(\#_0(V)\) denotes the number of zeros in \(V\).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=7mm,y=5mm,font=\small]
 \foreach \a/\piece/\shift in {1/1010/0,2/010/57}{
  \begin{scope}[xshift=\shift mm]
   \fill[black!10] (1,\a) rectangle (3,5);
   \draw[step=1,very thin,black!30] (0,0) grid (4,6);
   \foreach \i/\b in {1/1,2/0,3/0,4/1}
     \node[below] at (\i-.5,0) {\(\b\)};
   \foreach \i/\b in {1/1,2/1,3/0,4/1,5/0,6/1}
     \node[left] at (0,\i-.5) {\(\b\)};
   \draw (0,0)--(1,1)--(1,2)--(2,3)--(2,4)--(4,6);
   \draw[line width=1.35pt] (1,\a)--(1,2)--(2,3)--(2,4)--(3,5);
   \fill (1,\a) circle (1.8pt) (3,5) circle (1.8pt);
   \node[above left,inner sep=2pt] at (1,\a) {\scriptsize\((1,\a)\)};
   \node[above left,inner sep=2pt] at (3,5) {\scriptsize\((3,5)\)};
   \node at (2,-1.6) {\(V=\piece\)};
  \end{scope}
 }
\end{tikzpicture}
\caption{The same optimal alignment of \(x=1001\) and \(y=110101\)
with two choices of the starting vertex for the block \(00\).
The heavy segment assigns \(1010\) to the block on the left and
\(010\) on the right. Both segments score two.}
\label{fig:cuts}
\end{figure}

\subsection{The gain from replacing the zeros}\label{sec:cutintro}
Fix \(I,A,B,Y\). Choose an optimal path for \(F_0\) and vertices
\((I,j)\) and \((I+t,j')\) on it. Write \(V=Y_{(j,j']}\) and
\(z=L(0^t,V)\). The parts of this path before and after the chosen
segment contribute \(F_0-z\) matches. For any word \(Z\), we can
keep both parts and align \(Z\) optimally with \(V\) between them.
The suffix path is simply translated horizontally by \(|Z|-t\).
Consequently
\[
                   L(AZB,Y)\ge F_0-z+L(Z,V).
\]
Let \(U_a\) be the uniform law on binary words of length \(a\), and put
\[
 f_a(V)=\E_{Z\sim U_a}L(Z,V),\qquad
 B_a(I)=\E_{Z\sim U_a}L(AZB,Y).
\]
The expectations here average over \(Z\) alone. Taking expectations
in the preceding comparison and rearranging gives
\begin{equation}\label{eq:comparison}
 B_t(I)-F_0\ \ge\
 \big[f_a(V)-z\big]-\big[B_a(I)-B_t(I)\big].
\end{equation}
The left side is the conditional mean gain from restoring \(W\),
since \(B_t(I)=\E[L_n\mid I,A,B,Y]\). The first bracket is the gain
on the specified piece when we insert \(a\) random letters. The
second corrects for changing the length of the whole word. We are
free to choose \(a\) on the right even though the left side always
compares blocks of length \(t\).

Let \(v=|V|\) and let \(M(a,v)\) denote the mean LCS length of
independent words with laws \(U_a,U_v\). For the moment suppose
that \(V\) is typical, in the sense that its zero count is at most
\(v/2\) up to a small error on the scale \(t\), and \(f_a(V)\) is
close to \(M(a,v)\) on the same scale for the lengths we use.

For \(1/2+\rho\le v/t\le 2-\rho\), with \(\rho>0\) fixed, we take
\(a=t\). The second bracket in \eqref{eq:comparison} then vanishes.
By concavity of the limiting mean curve, \(M(t,v)\) exceeds \(v/2\)
by a positive multiple of \(t\) for large \(t\)
(Section~\ref{sec:shape}). This gives the required gain.

At either extreme, even a random block of length \(t\) may score
little more than the zeros. Section~\ref{sec:price} compares the
two brackets in \eqref{eq:comparison} at a typical start \(I\).
\begin{itemize}
\item If \(v/t<1/2+\rho\), choose \(a<t\). A shorter random block can
still match nearly all of \(V\), so the first bracket is bounded
below by a small negative error. The second is negative by a fixed
fraction of \(t-a\).
\item If \(v/t>2-\rho\), choose \(a>t\). On \(V\) the fresh block
can gain nearly \(a-t\) matches over the upper bound \(z\le t\).
The mean score on the whole pair increases by at most
\(\lambda(a-t)\) for some \(\lambda<1\), up to a smaller error.
\end{itemize}
We first choose the two replacement lengths with \(|a-t|\)
proportional to \(t\), then take \(\rho\) and the allowed errors
sufficiently small. In each case the difference of the brackets
is bounded below by a positive multiple of \(t\).

For \(v>2t\) we need information only about the prefix \(V_0\) of
length \(2t\). Indeed \(z\le t\) whatever the suffix contains, and
\(f_a(V)\ge f_a(V_0)\). To see the latter inequality, align \(Z\)
with \(V_0\), then take \(v-2t\) vertical steps to skip the rest of
\(V\). This reaches the cut \(j'\) of \(Y\) at which the
alignment of \(B\) begins. We need only a lower bound on the new
score, so this particular continuation suffices.

\subsection{Which cuts can an optimal path use?}
Call a cut \(j\) of \(Y\) exceptional if one of the typicality
estimates just described fails for a piece of length at most \(2t\)
starting there. Write \(E_j\) for this event. Its precise definition
is given in \eqref{eq:typ}. For each fixed \(j\), concentration gives
\(\Prob(E_j)\le C_1e^{-\kappa t}\). A sum over all \(n+1\) cuts
would lose this bound as \(n\to\infty\) with \(t\) fixed.

To restrict the sum, return to the original words \(X,Y\). For cuts
\(i,j\) put
\[
 H_i(j)=L(X_{(0,i]},Y_{(0,j]})+L(X_{(i,n]},Y_{(j,n]}).
\]
Concatenating the two optimal alignments shows that \(H_i(j)\) is the
best score through \((i,j)\). A path is \emph{admissible} at tolerance
\(u\ge0\) if its score is at least \(L_n-u\). Define
\[
 A_i(u)=\{j\in\{0,\ldots,n\}:L_n-H_i(j)\le u\},
 \qquad N_i(u)=|A_i(u)|.
\]
Thus \(j\) is \emph{accessible} from \(i\), meaning \(j\in A_i(u)\),
precisely when some admissible path visits \((i,j)\).

If an optimal path for the modified pair \(A0^tB,Y\) visits
\((I,j)\), the best score through this vertex equals the unrestricted
score for that pair. Restoring \(W\) changes each of the two scores
by at most \(t\). Hence \(j\in A_I(2t)\). Our main technical result
bounds the number of choices even when we enlarge the tolerance by
a fixed factor.

\begin{theorem}[Cut estimate]\label{thm:cut}
Let \(I\) be uniform on \(\{0,\ldots,n\}\), independently of the words.
For all \(b,C>0\),
\begin{equation}\label{eq:cut}
 \lim_{t\to\infty}\limsup_{n\to\infty}
       \Prob\{N_I(Ct)\ge e^{bt}\}=0 ,
 \qquad t\in\N .
\end{equation}
\end{theorem}

Thus at a uniform cut the number of accessible cuts is
subexponential in \(t\) in probability, with \(n\) tending to infinity
first. The estimate concerns their number regardless of how far
apart they are. Restricting \(I\) to \(\{0,\ldots,n-t\}\) changes
probabilities by at most \(t/(n+1)\). In particular, for each fixed
\(u\), \(N_I(u)\) is tight in \(n\). To see this, take \(Ct\ge u\)
large in \eqref{eq:cut}, then enlarge the threshold for the finitely
many remaining \(n\).

Why does a bound on the number of cuts help? For a deterministic
set of at most \(D\) cuts, the probability that any is exceptional
is at most \(DC_1e^{-\kappa t}\). But \(A_I(2t)\) is random.
A union bound now involves
\(\Prob(E_j,\ j\in A_I(2t))\). The letters following \(j\) determine
\(E_j\) and also enter the suffix score in \(H_I(j)\) and the optimum
\(L_n\). We have a bound on \(\Prob(E_j)\), but no such bound
conditional on \(j\in A_I(2t)\).

Section~\ref{sec:zero} resolves this dependence separately for each
fixed \(j\). Replace the next \(2t\) letters of \(Y\), or all remaining
letters if fewer, by independent fair letters. The new accessible
sets are independent of the \emph{old} event \(E_j\). Every deficit
\(L_n-H_I(l)\) changes by at most \(4t\), so with primes denoting
the new sets,
\[
                 A_I(2t)\subseteq A'_I(6t)\subseteq A_I(10t).
\]
Thus, if \(j\in A_I(2t)\) and \(N_I(10t)<D\), then
\(j\in A'_I(6t)\) and \(N'_I(6t)<D\). Their intersection is independent of \(E_j\), and
the resampled pair has the original law. We can now take out the factor \(C_1e^{-\kappa t}\)
before summing over \(j\). The sum that remains is the expected
number of accessible cuts at tolerance \(6t\) on the event that
there are fewer than \(D\) of them. Hence
\[
 \Prob\{\text{some }j\in A_I(2t)\text{ is exceptional}\}
 \le C_1e^{-\kappa t}D+\Prob\{N_I(10t)\ge D\}.
\]
Taking \(D=e^{\kappa t/2}\) makes both terms tend to zero in the
order of limits in \eqref{eq:cut}. Thus, with high probability,
the comparison applies to the piece used by the modified optimum.
Since \(|L_n-F_0|\le t\), the exceptional events cost little in
expectation. We may now fix one sufficiently large \(t\) to obtain
\eqref{eq:loss}. Section~\ref{sec:zero} gives the details.

\subsection{Strategy for the cut estimate}
We now explain why a large number of accessible cuts is unlikely.
For a prescribed block \(W\) of \(k\) letters of \(X\), let \(L'_n\)
be the optimum after replacing \(W\) by an independent \(W'\sim U_k\).
Given all letters outside \(W\), the original score concentrates
about its conditional mean on the scale \(\sqrt{k}\). In particular,
for fixed \(g>0\),
\[
 \Prob\{\E_{W'}L'_n-L_n\ge gk\}\le e^{-2g^2k}.
\]
The expectation averages only over the replacement. Thus the expected
fraction of starts admitting such a gain is small.

Suppose now that many well-separated cuts are accessible from the
same cut of \(X\) at tolerance \(Ct\). Follow an admissible path
through each of them. If these paths assign pieces \(V_1,\ldots,V_m\)
to a common block \(W\), with respective segment scores \(S_1,\ldots,S_m\),
then
\[
 L'_n-L_n\ge \max_{1\le l\le m}\{L(W',V_l)-S_l\}-Ct .
\]
Indeed, after seeing \(W'\) we can keep the exterior of whichever
path gives the greatest gain. When the \(S_l\) are close to
\(M(k,|V_l|)\), it suffices that \(W'\) score well above the mean
against one of the pieces. We describe three steps in making this
argument precise.

\subhead{A gain for one pair}
To overcome \(Ct\) with a gain of order \(gk\), we take \(k\) of
order \(t/g\). The number of alternatives available to us will be
\(m=\lceil e^{bt/10}\rceil\), where \(b>0\) can be arbitrarily small.
Thus the exponential rate of the probability of a gain for one pair
must be small compared with \(g\). Sections~\ref{sec:edit}--\ref{sec:restore}
construct a coupling of two uniform words under which the gain is
at least \(4gk\) with high probability, at a mutual information cost
of at most \(\eta gk\). We can prescribe \(\eta>0\) before choosing
\(g\). Under the independent law the probability of the gain is
then at least \(e^{-2\eta gk}\) for large \(k\), much larger than
\(1/m\) for our choice of \(\eta\).

\subhead{One replacement for many pieces}
Even for independent uniform \(V_l\), all the comparisons use the
same \(W'\). A large probability for a single pair could in principle
come from a small set of particularly favorable words \(W'\).
Lemma~\ref{lem:many} uses both uniform marginals of the coupling to
show that, for most collections of pieces, at least half of all
replacement words give a gain of \(3gk\) over the mean on some piece.

\subhead{Pieces chosen by the paths}
Disjoint intervals of \(Y\) fixed in advance contain independent
uniform words. Intervals chosen by following admissible paths need
not have this property. We therefore follow the paths across a
longer interval of \(X\) and consider many blocks of length \(k\)
within it. Section~\ref{sec:tests} exploits the order of the pieces
along each path to obtain simultaneous estimates for all choices
inside prescribed windows. Section~\ref{sec:geometry} controls the
possible locations of the windows themselves.

The conclusion is local. Apart from a negligible set of cuts, each
cut with too many alternatives starts an interval in which at least
half the block starts either admit a large conditional gain or fail
the length comparison of Section~\ref{sec:price}. Both kinds of
starts are rare. A covering argument in Section~\ref{sec:finish}
then proves \eqref{eq:cut}.

\subsection{Conventions}
All logarithms are natural. We include the empty word, of law \(U_0\).
Unless otherwise specified the two input words are independent and
uniform of the indicated lengths. For a positive scale \(a=a_{n,t}\)
and block parameter \(t\), we write
\[
 r_{n,t}=o_*(a)
 \quad\text{if}\quad
 \lim_{t\to\infty}\limsup_{n\to\infty}|r_{n,t}|/a_{n,t}=0 .
\]
The block parameter will also be denoted by \(h\) or \(k\).
We write \(R=o_{\Prob,*}(a)\) if \(\Prob\{|R|>\eps a\}=\ok\) for every
\(\eps>0\). Thus a property fails with probability \(\ok\) at an
independent uniform cut precisely when the expected number of cuts
where it fails is \(o_*(n)\). Constants may depend on fixed compact
intervals and tolerances.

We use the bounded differences inequalities \cite{Hoeffding,McD}
for a function \(F\) of independent variables. If changing the
\(i\)-th coordinate changes \(F\) by at most \(c_i\), then for
\(\lambda\in\mathbb R\) and \(z>0\),
\begin{equation}\label{eq:bd}
 \E e^{\lambda(F-\E F)}\le e^{\lambda^2\sum_i c_i^2/8},
 \qquad
 \Prob\{F-\E F\ge z\}\le \exp\!\left(-\frac{2z^2}{\sum_i c_i^2}\right).
\end{equation}

\section{The mean score along an optimal alignment}\label{sec:shape}

We first study a block sampled along an optimal path. For a typical
block we need to know both how many matches it contributes and how
many matches a fresh word would make with its assigned piece. The
difficulty is that the path chooses that piece using both words.
Lemma~\ref{lem:sample} gives the two estimates simultaneously. It
also shows that a positive fraction of the shorter piece is left
unmatched on average, a fact we shall use again in the coupling
construction.

\subsection{The mean curve}
Recall that \(M(a,v)=\E L(X_1\cdots X_a,Y_1\cdots Y_v)\).
We use the mean curve of Durringer, Hauser and Matzinger
\cite[\S2.5]{DHM} in homogeneous coordinates. For \(x,y\ge0\) put
\begin{equation}\label{eq:normalization}
 G(x,y)=\lim_{N\to\infty}N^{-1}M(\lfloor Nx\rfloor,\lfloor Ny\rfloor).
\end{equation}
In their normalization for two sequences,
\(\gamma(\lambda_1,\lambda_2)=G(2\lambda_1,2\lambda_2)\)
when \(\lambda_1,\lambda_2\ge0\) and \(\lambda_1+\lambda_2=1\).
In particular \(G(1,1)=\gamma(1/2,1/2)\) is the Chv\'atal--Sankoff
constant.

For completeness, concatenation gives
\(M(a+c,v+w)\ge M(a,v)+M(c,w)\). Since \(M\) is nondecreasing in
each argument, \(M(\lfloor Nx\rfloor,\lfloor Ny\rfloor)\) is
superadditive in \(N\). The limit in \eqref{eq:normalization}
therefore exists by Fekete's lemma and is at most \(\min(x,y)\).
It inherits symmetry, monotonicity and superadditivity from \(M\).
Adding a letter increases the score by at most one, so \(G\) is
also 1-Lipschitz in each coordinate. Taking subsequences gives
homogeneity for positive integer factors, hence for positive
rational factors and, by continuity, for all nonnegative factors.
Superadditivity and homogeneity imply concavity.

We shall use
\begin{equation}\label{eq:shape}
 M(a,v)\le G(a,v),\qquad
 \sup_{0\le a,v\le DN}|G(a,v)-M(a,v)|=o(N)
 \quad\text{for fixed }D<\infty ,
\end{equation}
where the lengths are integers. The first inequality follows from
\(M(Na,Nv)\ge N M(a,v)\). For the second, the coordinatewise
Lipschitz bounds and approximation on a finite mesh give uniform
convergence in \eqref{eq:normalization} on \([0,D]^2\).

\subsection{The embedding boundary}
When one word is at least twice as long as the other, the shorter
word can be matched up to a sublinear error. We also need to know
how fast the mean score changes as we leave this range. In
\eqref{eq:edge} below, increasing the shorter length from \(1\)
to \(1+\delta\) at the boundary \((1,2)\) increases the score by
nearly \(\delta\). This will rule out a supporting line that touches
the curve both at the boundary and at an interior ratio.

\begin{lemma}\label{lem:shape}
One has \(G(x,1)=\min(x,1)\) for \(x\le1/2\) or \(x\ge2\), with
strict inequality for \(1/2<x<2\). Furthermore there are sequences
\(\delta\downarrow0\) and \(\theta\uparrow1\), with \(\delta>0\), such that
\begin{equation}\label{eq:edge}
                       G(1+\delta,2)\ge1+\theta\delta .
\end{equation}
\end{lemma}
\begin{proof}
To embed a fixed word in an independent fair word, which we call
the text, match each successive target letter at its first occurrence
in the remaining text. By induction this greedy rule completes each
target prefix as early as any embedding. Continue the target
indefinitely and let \(Z_N\) count the matches in the first \(N\)
text letters. Each trial succeeds with conditional probability
\(1/2\) given the preceding trials, so \(Z_N\sim\Bin(N,1/2)\).
For a target of length \(\lfloor rN\rfloor\) the greedy score is
\(\min\{\lfloor rN\rfloor,Z_N\}\). Dividing by \(N\) and
taking expectations gives \(G(r,1)=r\) for \(0\le r\le1/2\).
Symmetry and homogeneity give the assertion for \(r\ge2\).

For \(1/2<r\le1\) fix the shorter word of length \(a=\lfloor rN\rfloor\).
A score at least \(a-d\), with \(d=\lfloor\eps N\rfloor\), requires one
of its \(\binom ad\) subsequences of length \(a-d\) to embed. For
\(0<\eps<(r-1/2)/2\) the probability for a specified subsequence is
at most \(e^{-c_rN}\) for large \(N\), by \eqref{eq:bd}, with \(c_r>0\)
independent of \(\eps\) in this range. Since
\(\log\binom ad\le N(\eps\log(e/\eps)+o(1))\), choosing \(\eps\)
small proves the strict gap. Symmetry and scaling cover \(1<r<2\).

For \eqref{eq:edge} we modify the greedy rule on an event where
sacrificing one match saves many letters of the text. Take two
independent infinite fair words as target and text. Process the
target in successive blocks of \(K\ge2\) letters. At the beginning
of each block, apply the following rule to the unused text.

If the target block is \(b\bar b^{K-1}\), where \(\bar b=1-b\),
and the text begins with \(\bar b^{K-1}\), omit the first target
letter and match the remaining \(K-1\) immediately. In all other
cases embed the entire block greedily. To test the exceptional
condition we need only read up to the first \(b\) or the first
\(K-1\) letters, whichever comes first. In the former case the
\(b\) is the first greedy match. Thus every letter inspected is
consumed, and successive pairs of text length consumed and score
earned are i.i.d.

Ordinary greedy matching consumes \(2K\) letters on average. On
the exceptional event, of probability \(p=4^{1-K}\), it would pass
over the first \(K-1\) letters and still have all \(K\) matches to
make. The conditional mean saving is therefore \(2K\) letters, at
a cost of one match. The modified rule has mean consumption
\(2K(1-p)\) and mean score \(K-p\). Set
\(\delta=p/(1-p)\), \(\theta=1-1/K\). For \(0<\eps<1\) run
\(\lfloor(1-\eps)(1+\delta)N/K\rfloor\) cycles. The target fits in
\(\lfloor(1+\delta)N\rfloor\) letters. By the law of large numbers
the text fits in \(2N\) letters with probability tending to one and
the score divided by \(N\) tends to
\[
 (1-\eps)(1+\delta)(1-p/K)=(1-\eps)(1+\theta\delta).
\]
Counting zero on overflow and letting \(\eps\downarrow0\) proves
\eqref{eq:edge}. Finally let \(K\to\infty\).
\end{proof}

\subsection{Supporting lines}
For \(z>0\), a supporting line of the concave function \(G(\,\cdot\,,1)\)
at \(z\) gives by homogeneity a linear function \(P\) with
\[
 P(x,y)=a_1x+a_2y\ge G(x,y),\qquad P(z,1)=G(z,1).
\]
The inequality holds throughout the nonnegative quadrant. The
advantage of \(P\) is that its values on the pieces of a partition
sum to its value on the whole pair. If the ratio of the total lengths
is \(z\), this sum equals the limiting score for the pair. The next
lemma shows that pieces with extreme length ratios incur a definite
loss relative to \(P\).

\begin{lemma}\label{lem:sep}
For any compact interval \(K_0\subset(1/2,2)\) there exist
\(1/2<r<1<R<2\) and \(\sigma>0\) such that, for every such \(P\)
at any \(z\in K_0\),
\begin{align}
 P(x,1)-G(x,1)&\ge\sigma &&(x\ge0,\ x\notin[r,R]),\label{eq:out}\\
 \min(x,1)-G(x,1)&\ge\sigma &&(r\le x\le R).\label{eq:in}
\end{align}
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:shape},
\[
 P(z,1)=G(z,1)<\min(z,1),\qquad P(2,1)\ge1,\qquad P(z,2z)\ge z .
\]
Comparing the first value with the other two shows that both
coefficients are positive, and then \(a_1z+a_2<\min(z,1)\) shows
that both are less than one. If \(P(1,2)=1\), then
\[
 1+a_1\delta=P(1+\delta,2)\ge G(1+\delta,2)\ge1+\theta\delta
\]
along the sequence in \eqref{eq:edge}, contradicting \(a_1<1\). Interchanging coordinates similarly excludes
\(P(2,1)=1\).

The triples \((z,a_1,a_2)\) form a closed subset of
\(K_0\times[0,1]^2\), by the defining inequalities. The gaps at
\((1/2,1)\) and \((2,1)\) thus have positive uniform minima. On
\([0,1/2]\) and \([2,\infty)\) the gaps are minimized at the inner
endpoints. Uniform continuity near these endpoints yields
\eqref{eq:out} with \(r\) close to \(1/2\) and \(R\) close to \(2\).
Now decrease \(\sigma\) to obtain \eqref{eq:in} by compactness.
\end{proof}

\subsection{Sampling along a path}
Houdr\'e and Matzinger \cite[Theorem~2.2]{HMdiag} compare the lengths
of pieces paired by an optimal alignment of two words of equal length.
We adapt their partition argument to words of lengths \(m,n\) with
\(m/n\) in a fixed compact interval \(K_0\subset(1/2,2)\). We also
need to control the expected score against a fresh word, conditional
on the piece selected by the path. For a fixed word \(V\) put
\[
                 f_a(V)=\E_{Z\sim U_a} L(Z,V).
\]
If \(V\) were an independent uniform word of length \(v\), the mean
of \(f_a(V)\) would be \(M(a,v)\). A piece chosen by an optimal path
may be biased, so we estimate deviations simultaneously over all
partitions of the first word.

Both \(f_a\) and \(L\) change by at most one per letter. Let
\(|X|=m\) and \(|Y|=n\). Partition \(Y\) at fixed cuts into pieces
\(Y^{(1)},\ldots,Y^{(q)}\) of lengths \(h_1,\ldots,h_q\).
For each choice of nonnegative integers \(v_1,\ldots,v_q\) summing
to \(m\), partition \(X\) into consecutive pieces \(V_j\) of lengths
\(v_j\) and put \(S_j=L(V_j,Y^{(j)})\).
Then
\begin{equation}\label{eq:sim}
 \E\max_{(v_j)}\sum_{j=1}^q |S_j-M(v_j,h_j)|
 \le \left[\frac{m+n}{2}\log\!\left(2^q
          \binom{m+q-1}{q-1}\right)\right]^{1/2}=:\mathcal R .
\end{equation}
To prove this, express each sum of absolute values as a maximum
over \(q\) signs. For fixed signs and lengths the signed sum is
centered, and changing any one letter changes at most one summand,
by at most one. There are \(D=2^q\binom{m+q-1}{q-1}\) choices of
signs and lengths. If \(T\) denotes the maximum, Jensen's inequality
and \eqref{eq:bd} give
\[
 \lambda\E T\le\log\E e^{\lambda T}
 \le \log D+\lambda^2(m+n)/8 \qquad(\lambda>0).
\]
Minimizing after division by \(\lambda\) proves \eqref{eq:sim}.
The identical argument applies to \(f_a(V_j)-M(a,v_j)\) for any
prescribed \(a\), since this difference is centered for fixed cuts
and depends only on the letters of \(V_j\).

Now choose the cuts of \(X\) along an optimal path. Each subpath is
optimal between its endpoints, so \(\sum_j S_j=L(X,Y)\). For a
supporting function at \(m/n\) we have
\(\sum_jP(v_j,h_j)=P(m,n)=G(m,n)\). Subtracting the scores and
using \eqref{eq:sim} gives
\begin{equation}\label{eq:slack}
 0\le \E\sum_j [P(v_j,h_j)-M(v_j,h_j)]
 \le G(m,n)-M(m,n)+\mathcal R .
\end{equation}
Every summand on the left is nonnegative. These estimates allow the
path and the vertices determining the cuts to depend on both words.

\begin{lemma}\label{lem:sample}
Let \(r,R\) be as in Lemma~\ref{lem:sep}. Divide \(Y\) into full
blocks of length \(h\) with an arbitrary fixed offset and at most two
shorter end pieces. Choose an optimal path and, in path order, one
vertex at each cut of this partition. Then sample a full block uniformly
at random, independently of these choices. Let \(V\) be the piece
of \(X\) assigned to it, \(v=|V|\), and \(S\) the subpath score. Uniformly for \(m/n\in K_0\), with \(n\) tending
to infinity before \(h\),
\begin{align}
 \Prob\{v/h\notin[r,R]\}&=\ok,\label{eq:ratio}\\
 |S-M(v,h)|+|f_a(V)-M(a,v)|&=o_{\Prob,*}(h)\label{eq:typical}
\end{align}
uniformly in the deterministic choice of \(a\ge0\). For some
\(\beta>0\) depending only on
\(K_0\), for every sufficiently large \(h\) and then every sufficiently
large \(n\),
\begin{equation}\label{eq:spare}
                   \E[\min(v,h)-S]\ge4\beta h .
\end{equation}
The same conclusions hold at an independent uniform start in
\(\{0,\ldots,n-h\}\) if the path and a vertex at each coordinate are
chosen without reference to the start.
\end{lemma}
\begin{proof}
Include empty end pieces of \(Y\) if needed to account for
horizontal steps before the first chosen vertex or after the last
one. Let \(q_0\) be the number of full blocks. Then \(q_0=n/h+O(1)\),
\(q=q_0+O(1)\), and the binomial bound in \eqref{eq:sim} gives
\(\mathcal R/n=O(\sqrt{\log(eh)/h})+o_n(1)\).
Each full block with \(v_j/h\notin[r,R]\) contributes at least
\(\sigma h\) to the sum in \eqref{eq:slack}, by homogeneity and
\eqref{eq:out}. Thus
\[
 \Prob\{v/h\notin[r,R]\}
 \le \frac{G(m,n)-M(m,n)+\mathcal R}{\sigma h q_0}.
\]
This proves \eqref{eq:ratio} by \eqref{eq:shape}. The two versions
of \eqref{eq:sim} bound the expectation of the left side of
\eqref{eq:typical} by \(2\mathcal R/q_0=o_*(h)\). This bound is
independent of \(a\), so \(a\) may also vary with the word lengths.

On \(v/h\in[r,R]\), \eqref{eq:in} gives
\(\min(v,h)-M(v,h)\ge\sigma h\). The actual deficit is always
nonnegative, so
\[
 \E[\min(v,h)-S]\ge\sigma h\Prob\{v/h\in[r,R]\}-\E|S-M(v,h)|.
\]
We may therefore take \(\beta=\sigma/8\). Finally, each possible
start belongs to exactly one of the \(h\) offsets. Mixing offsets
in proportion to their numbers of full blocks gives the uniform
start assertion.
\end{proof}

\section{Comparing three replacement lengths}\label{sec:price}

The comparison in \eqref{eq:comparison} requires two different
estimates. The first concerns the change in the optimal score on
the whole pair when the length of a random block is varied. The
second concerns the same change on a piece whose length is near
or beyond the embedding boundary. We shall show that these changes
differ by a positive multiple of the block length.

Let \(|X|=|Y|=n\). For \(0\le i\le n-k\) write \(X=AWB\), with
\(|A|=i\) and \(|W|=k\). As in Section~\ref{sec:cutintro}, put
\[
 B_a(i)=\E_{Z\sim U_a} L(AZB,Y),\qquad
 \band=[1/2+\rho,\,2-\rho].
\]
Here \(k\) is implicit in \(B_a(i)\). For a fixed start \(i\),
\(B_k(i)\) is the conditional mean of \(L_n\) given \(A,B,Y\).
The difference \(B_a(i)-L_n\) measures the change on the whole pair.
On a piece of length \(v\), we compare \(M(a,v)\) with the largest
score \(\min(k,v)\) that \emph{any} old block could attain. This
last choice will allow us to use the estimate both for \(0^k\)
and for segments of arbitrary admissible paths.

\begin{proposition}\label{prop:price}
There exist \(0<\rho<1/4\), \(0<\tau<\rho/64\) and integer sequences
\(h=h(k)\), \(\ell=\ell(k)\) with \(h<k<\ell\) for large \(k\) such
that the following holds. With probability \(1-\ok\), an independent
uniform start \(i\) satisfies both
\begin{equation}\label{eq:price0}
 |B_k(i)-L_n|\le\tau k
\end{equation}
and, simultaneously for all integers \(v\ge0\) with \(v/k\notin\band\),
\begin{equation}\label{eq:price1}
 \max_{a\in\{h,\ell\}}\{M(a,v)-\min(k,v)-(B_a(i)-L_n)\}
       \ge 3\tau k .
\end{equation}
We call such a start \emph{regular} at length \(k\).
\end{proposition}

\begin{proof}
\subhead{The change on the whole pair}
Take the constants in Lemma~\ref{lem:sep} for a compact neighborhood
of 1 in \((1/2,2)\), decreasing \(\sigma\) if necessary so that
\(\sigma<1\). Put \(c_0=\sigma/(2R)\), \(\lambda_0=1-\sigma\). For
a fixed \(0<\delta<2r-1\) set
\[
             h=\lfloor k/(1+\delta)\rfloor,\qquad
             \ell=\lfloor(1+\delta)k\rfloor .
\]
We first show that, at a uniform start,
\begin{equation}\label{eq:increment}
 \begin{aligned}
 B_k(i)-B_h(i)&\ge c_0(k-h)-o_{\Prob,*}(k),\\
 B_\ell(i)-B_k(i)&\le\lambda_0(\ell-k)+o_{\Prob,*}(k).
 \end{aligned}
\end{equation}

Replace \(W\) by a fresh \(Z\sim U_a\), for \(a=h\) or \(\ell\).
The useful direction of comparison is to start with an optimum
\emph{after} this replacement and then return to length \(k\).
This gives a lower bound on \(B_k(i)-B_a(i)\) in both cases.
The word \(AZB\) is uniform, independent of \(i\), and its feasible
starts for a block of length \(a\) are exactly \(0,\ldots,n-k\).
Fix an optimal path and vertex rule depending on the new pair alone.
Let \(V\) be the \(Y\) piece assigned to \(Z\), let \(v=|V|\), and
let \(S\) be the score there. Keeping the rest of this path gives
\begin{equation}\label{eq:keep}
                B_k(i)\ge L(AZB,Y)-S+f_k(V).
\end{equation}
Lemma~\ref{lem:sample} with the words interchanged applies because
\(n/(n-k+a)\to1\) for fixed \(k\). Thus \(v/a\in[r,R]\) except with
probability \(\ok\), and by \eqref{eq:shape},
\[
             f_k(V)-S=G(k,v)-G(a,v)+o_{\Prob,*}(k).
\]
For \(a=h\) and \(v/h\in[r,R]\), we have \(k\le2v\) for large \(k\).
Concavity along the segment from \((h,v)\) to \((2v,v)\) gives
\[
 G(k,v)-G(h,v)\ge\frac{k-h}{2v-h}\,[v-G(h,v)]\ge c_0(k-h),
\]
using \eqref{eq:in} and symmetry. For \(a=\ell\), concavity from
\((0,v)\) instead gives
\[
 G(\ell,v)-G(k,v)\le(\ell-k)\frac{G(\ell,v)}{\ell}
                         \le\lambda_0(\ell-k)
\]
on \(v/\ell\in[r,R]\).

To pass to conditional expectations, let \(b_h=c_0(k-h)\),
\(b_\ell=-\lambda_0(\ell-k)\) and
\(D_a=(b_a-f_k(V)+S)_+\). The preceding estimates give
\(D_a=o_{\Prob,*}(k)\). Since \(D_a/k\) is bounded, we also have
\(\E D_a=o_*(k)\). Conditioning \eqref{eq:keep} on \(A,B,Y,i\)
now gives
\[
 B_k(i)-B_a(i)\ge b_a-\E[D_a\mid A,B,Y,i].
\]
Markov's inequality for the conditional error proves \eqref{eq:increment}.

\subhead{The change near the embedding boundary}
The first slope in \eqref{eq:increment} is bounded away from zero
and the second away from one. By contrast, \eqref{eq:edge} allows
the corresponding slopes for short and long pieces to be arbitrarily
close to zero and one, respectively.
Now choose a pair \(\delta,\theta\) in \eqref{eq:edge} with
\[
 \delta<2r-1,\qquad \theta>\lambda_0,\qquad (1-\theta)/2<c_0 .
\]
By \eqref{eq:shape}, homogeneity and symmetry, \eqref{eq:edge} gives
\begin{align*}
 M(\ell,2k)&\ge k+\theta(\ell-k)-o(k),\\
 M(h,\lfloor k/2\rfloor)&\ge k/2-(1-\theta)(k-h)/2-o(k).
\end{align*}
For the second line, interchange the coordinates in \eqref{eq:edge}
and multiply by \(k/(2(1+\delta))\). Both \(M(\ell,v)\) and
\(v-M(h,v)\) are nondecreasing and 1-Lipschitz in \(v\). Choose
\(\rho,\tau\) as in the statement so small that
\[
 \rho+6\tau<
 \min\left\{(\theta-\lambda_0)\delta,\,
  \big(c_0-(1-\theta)/2\big)\frac{\delta}{1+\delta}\right\}.
\]
For all large \(k\) we obtain
\begin{align*}
 v\ge(2-\rho)k&\ \Longrightarrow\
 M(\ell,v)\ge k+\lambda_0(\ell-k)+5\tau k,\\
 v\le(1/2+\rho)k&\ \Longrightarrow\
 M(h,v)\ge v-c_0(k-h)+5\tau k .
\end{align*}
Finally \eqref{eq:bd} in \(W\) alone gives \eqref{eq:price0} except
with probability at most \(2e^{-2\tau^2k}\). On this event of high
probability, when the two errors in \eqref{eq:increment} are also
at most \(\tau k\), we have
\[
 B_\ell(i)-L_n\le\lambda_0(\ell-k)+2\tau k,\qquad
 B_h(i)-L_n\le-c_0(k-h)+2\tau k.
\]
Subtracting gives \eqref{eq:price1}, with \(a=\ell\) for long
pieces and \(a=h\) for short ones.
\end{proof}

One consequence will be useful in Section~\ref{sec:tests}. At a
regular start, an admissible path can assign a piece of extreme
length to the block only if the piece itself has an unusually low
expected score against a shorter or longer random word.

\begin{corollary}\label{cor:band}
Let \(i\) be regular and \(u\le\tau k\). On any admissible path choose
vertices at first coordinates \(i,i+k\), and let \(V\) be the
intervening \(Y\) piece. If
\[
          f_a(V)\ge M(a,|V|)-\tau k\qquad(a=h,\ell),
\]
then \(|V|/k\in\band\).
\end{corollary}
\begin{proof}
The segment contributes at most \(\min(k,|V|)\). Keeping the path
outside it yields \(B_a(i)\ge L_n-u-\min(k,|V|)+f_a(V)\), so the
maximum in \eqref{eq:price1} is at most \(2\tau k\).
\end{proof}

\section{A constant block and the variance}\label{sec:zero}

Assume Theorem~\ref{thm:cut}. We return to the setting of
Section~\ref{sec:strategy}. Take \(k=t\) in Proposition~\ref{prop:price}
and choose \(I\) uniformly from \(\{0,\ldots,n-t\}\), independently
of the words. Write \(X=AWB\) with \(|A|=I\), \(|W|=t\), and put
\(F_0=L(A0^tB,Y)\). We first give a deterministic criterion for
\(L_n-F_0\ge\tau t\). It separates a condition on \(I\) from a
condition on the letters following a cut of \(Y\).

\subsection{The score at a typical cut}
Call a cut \(j\) of \(Y\) \emph{typical} if, for every integer
\(0\le v\le\min(2t,n-j)\), the word \(V=Y_{(j,j+v]}\) satisfies
\begin{equation}\label{eq:typ}
 \#_0(V)\le v/2+\tau t,\qquad
 f_a(V)\ge M(a,v)-\tau t\quad(a=h,t,\ell).
\end{equation}
Write \(E_j\) for the event that \(j\) is exceptional, i.e., fails
this condition. For a prescribed \(j,v\), the four functions in
\eqref{eq:typ} have coordinate oscillations at most one on at most
\(2t\) independent letters. By \eqref{eq:bd} and a union bound,
\[
 \Prob(E_j)\le 4(2t+1)e^{-\tau^2t}\le C_1e^{-\kappa t}
\]
for constants \(C_1,\kappa>0\) independent of \(n,j\).

\begin{lemma}\label{lem:zero}
For all large \(t\), if \(I\) is regular and an optimum for \(F_0\)
passes through \((I,j)\) at a typical cut \(j\), then
\(L_n-F_0\ge\tau t\).
\end{lemma}
\begin{proof}
Choose a subsequent vertex \((I+t,j')\) of this optimal path.
Put \(v=\min(j'-j,2t)\) and \(V=Y_{(j,j+v]}\). Let \(z\) denote
the score on the entire segment from \((I,j)\) to \((I+t,j')\).
Then
\[
                  z\le\min(t,v,v/2+\tau t).
\]
For \(j'-j\le2t\) this follows from \eqref{eq:typ}. Otherwise the
right side equals \(t\), the number of zeros available for matching.

For a replacement \(Z\) of length \(a\), follow the old path up to
\((I,j)\), match \(Z\) optimally with \(V\), and go vertically from
\((I+a,j+v)\) to \((I+a,j')\). Append the old suffix path translated
by \(a-t\) in the first coordinate. The vertical steps cost no
matches on either exterior segment. Averaging the score of this
path over \(Z\sim U_a\) gives
\[
 B_a(I)\ge F_0-z+f_a(V)\ge F_0-z+M(a,v)-\tau t
                  \qquad(a=h,t,\ell).
\]
Thus \(L_n-F_0\ge M(a,v)-z-(B_a(I)-L_n)-\tau t\).
For \(v/t\notin\band\), apply \eqref{eq:price1} and \(z\le\min(t,v)\)
to get \(L_n-F_0\ge2\tau t\). Otherwise the chord joining
\((1/2,1/2)\) and \((2,1)\) on the graph of \(G(1,\cdot)\) gives
\[
            G(t,v)-v/2\ge (2t-v)/6\ge \rho t/6 .
\]
Using \(a=t\), \eqref{eq:price0} and \eqref{eq:shape}, we get
\(L_n-F_0\ge(\rho/6-3\tau)t-o(t)\ge\tau t\).
\end{proof}

\subsection{Resampling at a prescribed cut}
Put \(d_j=L_n-H_I(j)\). A cut used by an optimum for \(F_0\) satisfies
\(d_j\le2t\), since changing \(W\) changes both the unrestricted
optimum and the optimum through that cut by at most \(t\).
We must therefore bound the probability of
\(\bigcup_{j=0}^n(E_j\cap\{d_j\le2t\})\). Fix \(D>0\) and first
restrict to \(N_I(10t)<D\).

For each term of this union, perform a separate resampling.
With \(j\) fixed, replace \(Y_{(j,\min(j+2t,n)]}\) by an independent
uniform word of the same length. Denote the recomputed quantities
by primes. Both \(L_n\) and every \(H_I(l)\) change by at most
\(2t\), so \(|d'_l-d_l|\le4t\) simultaneously for all \(l\). Hence
\[
 \{d_j\le2t,\ N_I(10t)<D\}
    \subseteq \{d'_j\le6t,\ N'_I(6t)<D\}.
\]
The event on the right depends only on the resampled pair and \(I\),
whereas \(E_j\) depends only on the discarded letters. Independence
and equality in law thus give
\begin{align*}
 \Prob(E_j,\ d_j\le2t,\ N_I(10t)<D)
 &\le\Prob(E_j)\Prob\{d'_j\le6t,\ N'_I(6t)<D\}\\
 &\le C_1e^{-\kappa t}\Prob\{d_j\le6t,\ N_I(6t)<D\}.
\end{align*}
Only now do we sum over \(j\). The sum of the probabilities on
the right is \(\E[N_I(6t)\ind_{\{N_I(6t)<D\}}]\le D\), so
\begin{equation}\label{eq:resample}
 \Prob\{\exists\,j\in A_I(2t)\text{ exceptional}\}
 \le C_1e^{-\kappa t}D+\Prob\{N_I(10t)\ge D\}.
\end{equation}
With \(D=e^{\kappa t/2}\), Theorem~\ref{thm:cut} gives
\(\Prob\{N_I(10t)\ge D\}=\ok\). Restricting the uniform cut to
feasible starts costs at most \(t/(n+1)\) in total variation.
Combining \eqref{eq:resample}, Proposition~\ref{prop:price} and
Lemma~\ref{lem:zero} proves
\[
                   \Prob\{L_n-F_0<\tau t\}=\ok .
\]

\begin{proof}[Proof of Theorem~\ref{thm:main} given Theorem~\ref{thm:cut}]
Put \(p_{n,t}=\Prob\{L_n-F_0<\tau t\}\). Since changing \(t\)
letters changes the score by at most \(t\),
\[
 t^{-1}\E(L_n-F_0)\ge\tau(1-p_{n,t})-p_{n,t}.
\]
As \(p_{n,t}=\ok\), we can fix a single \(t\) for which
\eqref{eq:loss} holds with \(\alpha=\tau/2\) for all large \(n\).
Recall the occurrence count \(C_t(X)\) from Section~\ref{sec:strategy}.
Writing \(p=2^{-t}\) and \(N=n-t+1\), we have
\[
 C_t(X)=\sum_{i=0}^{n-t}\ind_{\{X_{(i,i+t]}=0^t\}},\qquad
 \Var C_t(X)\le N(2t-1)p(1-p).
\]
Indeed each indicator is independent of all but at most \(2t-1\)
indicators, including itself, and each covariance is at most \(p(1-p)\)
by Cauchy--Schwarz. The covariance identity
\eqref{eq:countcov} now gives
\[
 \Var L_n\ge\Var(\E[L_n\mid X])
 \ge \frac{(Np\tau t/2)^2}{N(2t-1)p(1-p)}
 =\frac{\tau^2 t^2(n-t+1)}{4(2t-1)(2^t-1)} .
\]
This proves both lower bounds for large \(n\). For each \(n\ge1\),
the values \(0\) and \(n\) occur with positive probability. Decreasing
\(c\) handles the finitely many remaining lengths for \(\Var L_n\).
\end{proof}

\section{Increasing the score by coupling uniform words}\label{sec:edit}

It remains to prove Theorem~\ref{thm:cut}. We begin with a single
pair of words of lengths \(k,v\). The purpose of the next three
sections is to make a gain of order \(k\) over the independent mean
likely by introducing a small amount of dependence between the words.
Both words must remain uniform. The important quantity is the ratio
of the mutual information to the gain.

For discrete laws we write
\[
 \Ent(P)=-\sum_x P(x)\log P(x),\qquad
 \KL(P\Vert Q)=\sum_xP(x)\log\frac{P(x)}{Q(x)} .
\]
We use the usual conventions at zero and write
\(\Ent(U)=\Ent(\law(U))\) and
\(\MI(U;V)=\KL(\law(U,V)\Vert\law(U)\otimes\law(V))\).
We use the chain rule, concavity of entropy and the data processing
inequality in their discrete forms \cite[Chap.~2]{CT}. All words in
the construction have bounded lengths for fixed input lengths.

\begin{theorem}[Uniform coupling]\label{thm:couple}
Fix a compact interval \(\mathcal K\subset(1/2,2)\) and \(\eta>0\).
There are \(g,c_1>0\) such that for every sufficiently large \(k\) and
every integer \(v\) with \(v/k\in\mathcal K\) one can couple \(U_k\)
and \(U_v\) by a law \(Q_{k,v}\) satisfying
\begin{align}
 \KL(Q_{k,v}\Vert U_k\otimes U_v)&\le\eta gk,\label{eq:info}\\
 Q_{k,v}\{L\ge G(k,v)+4gk\}&\ge1-e^{-c_1k}.\label{eq:gain}
\end{align}
An arbitrarily small positive upper bound on \(g\) may be prescribed.
\end{theorem}

To see what \(\eta\) controls, let \(E\) be the event in
\eqref{eq:gain} and \(P=U_k\otimes U_v\). Data processing under
the indicator of \(E\), and the upper bound \(\log 2\) on binary
entropy, give
\[
 Q_{k,v}(E)\log(1/P(E))\le\KL(Q_{k,v}\Vert P)+\log 2 .
\]
It follows that \(P(E)\ge\exp(-(\eta+o(1))gk)\). This explains
the scale of \eqref{eq:info}. For the simultaneous comparisons in
Lemma~\ref{lem:many} we shall also need the two marginal identities
for \(Q_{k,v}\).

\subhead{Construction of the coupling}
Start with independent uniform words \(X,Y\) of lengths \(m,n\),
where \(m/n\) belongs to a fixed compact interval
\(K_0\subset(1/2,2)\). All estimates through Section~\ref{sec:restore}
are uniform over these ratios. We keep \(Y\) fixed and modify \(X\)
in three stages.

First we copy parts of \(Y\) into \(X\) along an optimal alignment.
Copying a whole piece allows us to match letters previously skipped.
It matters that the resulting optimal alignment can be recovered
from the new pair. This will let us compare entropies block by block
without recording a separate description of the path.

Next we randomize the choice of pieces to copy. Section~\ref{sec:entropy}
shows that a sequence of independent selections on successively
larger blocks reduces the information per copied letter. Finally,
the edited word \(X'\) has random length and a nonuniform law.
Section~\ref{sec:restore} couples it to a uniform word of the original
length while retaining a positive fraction of the gain.

\subsection{Edits preserving the canonical alignment}
Order paths lexicographically by \(\dstep<\hstep<\vstep\), with
the step notation of Section~\ref{sec:grid}. Call the first optimal
path in this order the \emph{canonical path}. Every subpath is
canonical between its endpoints, since a better or earlier subpath
could be substituted into the full path.

Two features of this order will be used repeatedly. First, whenever
the next two letters agree, the canonical path matches them. Indeed,
if the first match of an optimum uses either initial letter, it can
use both instead. If neither is used, their match can be prepended,
contradicting optimality. Second, the consecutive steps
\(\vstep\hstep\) cannot occur, since interchanging them preserves
the score and gives an earlier path.

\begin{lemma}\label{lem:edit}
Each of the following operations on \(X\) and its canonical path
produces the canonical path for the new pair.
\begin{enumerate}
\item Delete a letter skipped by an \(\hstep\) and erase that step.
\item At the first \(\vstep\) of a vertical run, insert the corresponding
letter of \(Y\) at the current cut of \(X\) and replace this \(\vstep\)
by a \(\dstep\).
\end{enumerate}
The score stays unchanged in the first case and increases by one in
the second.
\end{lemma}
\begin{proof}
\subhead{Deletion}
The shortened path is optimal because deletion cannot increase
the LCS length and the erased step contributed no match. Suppose
the deleted letter was \(X_{i+1}\). In any path for the shorter
word insert a horizontal step on the first visit to column \(i\).
This operation gives a path for the old pair with the same score
and preserves lexicographic order. Indeed, two paths that agree
up to their first difference either have the insertion at the same
place in this common prefix or differ before either insertion.
The operation recovers the original path from the shortened one,
since a vertical step could not immediately precede the erased
horizontal step. An earlier optimum for the shorter pair would
therefore give an earlier optimum for the original pair.

\subhead{Insertion}
The specified edit gains one match, the most possible on inserting
one letter. Every new optimum must match the inserted letter, since
otherwise its score was attainable before the edit. Turning that
match into a vertical step projects the new optimum to an old one.

Suppose the insertion is at cut \(i\). In the edited path the new
diagonal step leaves the first vertex in column \(i\), since the
replaced vertical step began a vertical run. An earlier optimum
cannot first improve on the edited path at this diagonal step,
which is first in the ordering. If the paths first differ earlier,
neither can yet use the inserted letter at that step. If they first
differ later, they have already used it identically. In either case
projection preserves the first difference and contradicts canonicity
of the original path.
\end{proof}

\subsection{Copying a block of the second word}
We index the path by the letters of \(Y\), whose number is unchanged
by the edits. Set aside the initial and terminal runs of horizontal
steps, either of which may be empty. In the remaining path the
\(j\)-th \emph{cell} consists of the step using \(Y_j\) and all
horizontal steps up to the next cell. In particular the last cell
has just one step. Consecutive cells specify a pair of words, namely
the two pieces traversed by their steps.

The pair of words of an interval of cells determines the entire
subpath by canonicity. When recovering the cells of such an interval
we include any trailing horizontal steps in its last cell. Only the
two end runs of the \emph{full} path are set aside. This distinction
ensures that subdividing an interval gives the same cells as the
original partition.

To \emph{copy} an interval, first delete all its horizontal steps
and the corresponding letters of \(X\). Leave the initial vertical
steps unchanged. After the first diagonal step, convert each vertical
step in order into a diagonal by inserting the corresponding letter
of \(Y\). At the time of each insertion the preceding step is
diagonal, so Lemma~\ref{lem:edit} applies. If there is no diagonal,
the interval consists entirely of vertical steps and remains unchanged.
We may perform these operations on disjoint intervals, even adjacent
ones. The end runs and all unselected cells remain unchanged, and
the new pair determines the edited path and its cells.

For example, with \(X=000110\) and \(Y=101000\) the two paths in
Figure~\ref{fig:edit} show the operation on the entire interval.
The initial vertical step remains, the two horizontal steps disappear,
and one of the previously skipped letters is copied.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=5.35mm,y=4.8mm,font=\small]
  \begin{scope}
    \draw[step=1,very thin,black!22] (0,0) grid (6,6);
    \foreach \i/\b in {1/0,2/0,3/0,4/1,5/1,6/0}
       \node[below] at (\i-.5,0) {\(\b\)};
    \foreach \i/\b in {1/1,2/0,3/1,4/0,5/0,6/0}
       \node[left] at (0,\i-.5) {\(\b\)};
    \draw[thick] (0,0)--(0,1)--(1,2) (1,3)--(3,5) (5,5)--(6,6);
    \draw[very thick,densely dashed] (1,2)--(1,3) (3,5)--(5,5);
    \foreach \p in {(0,0),(0,1),(1,2),(1,3),(2,4),(3,5),(4,5),(5,5),(6,6)}
      \fill \p circle (1.15pt);
    \node at (3,-1.65) {\(X=000110\)};
  \end{scope}
  \draw[-{Stealth[length=5pt]},thick] (7.05,3)--(10.45,3)
    node[midway,above] {copy};
  \begin{scope}[xshift=64.2mm]
    \draw[step=1,very thin,black!22] (0,0) grid (5,6);
    \foreach \i/\b in {1/0,2/1,3/0,4/0,5/0}
       \node[below] at (\i-.5,0) {\(\b\)};
    \foreach \i/\b in {1/1,2/0,3/1,4/0,5/0,6/0}
       \node[left] at (0,\i-.5) {\(\b\)};
    \draw[thick] (0,0)--(0,1)--(5,6);
    \draw[line width=1.8pt] (1,2)--(2,3);
    \foreach \p in {(0,0),(0,1),(1,2),(2,3),(3,4),(4,5),(5,6)}
      \fill \p circle (1.15pt);
    \node at (2.5,-1.65) {\(X'=01000\)};
  \end{scope}
\end{tikzpicture}
\caption{The vertical word is \(Y=101000\), read from bottom to top.
Dashed steps on the left are edited. The heavy diagonal on the right
uses the inserted letter. The score rises from four to five.}
\label{fig:edit}
\end{figure}

For a block of \(B\) cells let \(a\) be its original \(X\) length,
\(S_0\) its score, and \(j\) the number of initial vertical steps.
The edited \(X\) piece consists of the last \(B-j\) letters of the
\(Y\) block, all matched. Thus the score increases by \(B-j-S_0\). If \(a=0\), all steps are vertical
and the edit does nothing. If \(a>0\), the initial vertical steps
face a fixed \(X\) letter and can skip only its complement. Hence for
any block with prescribed location in \(Y\),
\begin{equation}\label{eq:lead}
 \E[j\ind_{\{a>0\}}]\le\sum_{l=1}^B 2^{1-l}\le2.
\end{equation}
Indeed, \(\{a>0,\ j\ge l\}\) requires the first \(l\) letters of the
block to agree. This argument takes probability under the original
law of \(Y\), without conditioning on the path.

\subsection{The law of a sampled block}
The partition into cells depends on both words. The resulting
\(X\) pieces need not be uniform even conditional on their lengths.
We next bound the probability that a sampled pair belongs to a set
which is small under the independent laws at the various lengths.

Let \(b\mid n\), \(a_b=n/b\). Choose one of the \(a_b\) successive
\(b\)-cell blocks uniformly, independently of the words, and let \(p\)
be the resulting law of its word pair \((x,y)\). On pairs with
\(|y|=b\) use the measure
\[
                      u_b(x,y)=2^{-b-|x|}.
\]
Its restriction to \(|x|=a\) is \(U_a\otimes U_b\). In particular
\(u_b\) is a reference measure of infinite total mass.

\begin{lemma}\label{lem:pool}
For any set \(E\) of word pairs with second length \(b\),
\begin{equation}\label{eq:pool}
                     p(E)\le C\sqrt{b\,u_b(E)} .
\end{equation}
If \(q\) is the corresponding law after copying any random collection
of disjoint intervals within the blocks, then for some \(c>0\),
\begin{equation}\label{eq:tail}
          \E_q[(b+|x|)\ind_{\{|x|>11b\}}]\le Ce^{-cb}.
\end{equation}
\end{lemma}
\begin{proof}
Let \(Z\) count the blocks whose word pairs belong to \(E\).
Fix \(l\) of the \(Y\) blocks. If all \(l\) pairs belong to \(E\),
there must exist \(l\) ordered, disjoint pieces of \(X\) witnessing
this, possibly empty. We may ignore the condition that they come
from the canonical path. Their starting cuts are weakly increasing,
giving at most \(\binom{m+l}{l}\) possibilities. For given starts
and feasible lengths \(a_1,\ldots,a_l\), disjointness gives the
probability
\[
                 \prod_{i=1}^l (U_{a_i}\otimes U_b)(E).
\]
After forming this product, summing over all nonnegative lengths
gives the upper bound \(u_b(E)^l\) for each choice of starts. Expanding \(2^Z\)
by subsets of successful blocks, we find
\begin{align*}
 2^{\E Z}\le \E 2^Z
 &\le \sum_{l=0}^{a_b}\binom{a_b}{l}\binom{m+l}{l}u_b(E)^l\\
 &\le\sum_{l\ge0}\frac{[a_b(m+a_b)u_b(E)]^l}{(l!)^2}
 \le \exp\!\left(2\sqrt{a_b(m+a_b)u_b(E)}\right).
\end{align*}
The last sum is bounded by the square of an exponential series.
Since \(\E Z=a_b p(E)\) and \(m\le2n\), this gives \eqref{eq:pool}.

A transition is a change of letter between consecutive positions.
In an input block each horizontal stretch faces a fixed \(Y\) letter,
so it spells a constant word. Here we use the exclusion of the
terminal horizontal run. Each cell contributes at most one diagonal
letter and one constant stretch, so \(x\) has at most \(2b\)
transitions. Under \(U_a\) the first bit and the \(a-1\) transition
indicators are independent fair bits, since they determine the word
bijectively. Applying \eqref{eq:pool} to this restriction and the
binomial tail yields
\[
              p\{|x|=a\}\le C\sqrt b\,e^{-c a}\qquad(a>10b).
\]
The output length is at most the input length plus \(b\).
Summing the tail, with a smaller \(c\), proves \eqref{eq:tail}.
\end{proof}

We will compare entropies before and after copying. Each additional
fair bit contributes \(\log 2\) to entropy, so for variable lengths
we subtract the actual entropy from the expected length times
\(\log 2\).

For a finitely supported law \(\mu\) on these pairs define
\begin{equation}\label{eq:J}
 J_b(\mu)=\sum_{x,y}\mu(x,y)\log\frac{\mu(x,y)}{u_b(x,y)}
            =(b+\E_\mu|x|)\log 2-\Ent(\mu).
\end{equation}
Because the length can vary, \(J_b\) can be negative. With \(A=|x|\),
\(J_b(\mu)+\Ent(A)\) is the mean conditional divergence from
\(U_A\otimes U_b\) given \(A\). In particular
\begin{equation}\label{eq:Jlower}
 J_b(\mu)\ge-\Ent(A)\ge-1-\log(1+\E A).
\end{equation}
For the second inequality compare the law of \(A\) with the geometric
law on the nonnegative integers of the same mean \(a>0\), and use
\(a\log(1+1/a)\le1\). The zero-mean case is immediate.

\section{The information cost of selecting blocks}\label{sec:entropy}

Fix a basic length \(B\). Partition the \(Y\) coordinates into successive
blocks at each of the nested lengths
\[
                B\mid M_1\mid\cdots\mid M_H\mid n,\qquad M_1\ge2 .
\]
On each \(M_j\)-block toss a coin of success probability
\(s_j\in(0,1/2]\). All coins are independent of one another and of
the words. A block is active if its coin and those of all its ancestors
succeed. Copy each basic block in an active \(M_1\)-block, performing
the edit separately on each basic block. With no levels copy all
basic blocks. Write
\[
     d_j=\prod_{i=j}^H s_i,\qquad d_{H+1}=1,\qquad d=d_1 .
\]
Thus \(d=1\) when \(H=0\). Given the words, each basic block is copied
with probability \(d\). Let \(S\) be the set of positions of the
\emph{original} \(X\) in these blocks and \(X'\) the variable-length
output. There are two sources of dependence to control. The positions in
\(S\) depend on the input through the optimal path, even though the
coins are independent of the words. Also, the letters copied into
\(X'\) convey information about \(Y\). The next proposition makes
both costs small compared with \(dn\), the expected number of
selected cells. This is the scale of the gain in score.

\begin{proposition}\label{prop:thin}
For every fixed \(B\) and all \(\omega,\chi>0\) we can choose a finite
number \(H\ge1\) of levels, their lengths and probabilities, so that
for all large multiples \(n\) of \(M_H\),
\begin{equation}\label{eq:two}
 \E|S|\le md,\qquad
 \MI(S;(X,Y))\le\omega dn,\qquad
 J_n(\law(X',Y))\le\chi dn .
\end{equation}
The density \(d>0\) is fixed before \(n\) tends to infinity and may
be made arbitrarily small.
\end{proposition}

The proof has two parts. We estimate the information in \(S\) by
describing the selected intervals of \(X\). For \(X'\) we show that
adding one more level of selection roughly halves the bound on
\(J_n/(dn)\). The latter assertion requires an estimate for a
mixture on one block and a way of combining blocks whose locations
in \(X\) are dependent.

\subsection{The locations of selected letters}
We first show that for any choice of levels with \(H\ge1\),
\begin{equation}\label{eq:mask}
         \MI(S;(X,Y))\le Cn\sum_{j=1}^H
                  d_j\,\frac{\log(eM_j)}{M_j}.
\end{equation}
The factor \(d_j\) must be retained even for very small \(s_j\).
Estimating the entropy of the coin outcomes alone would introduce a
factor of order \(\log(1/s_j)\).

The nested partitions form a tree, with the full interval as root.
A block at level \(j+1\) has as children the level-\(j\) blocks it
contains, and the children of the root are the level-\(H\) blocks.
Associate to each block its interval of \(X\) on the canonical path,
taking all of \(X\) for the root. Starting at the root, record for
each recorded parent the starts and lengths of the nonempty \(X\)
intervals of its active children, in spatial order. Keep the parent
links and omit the \(Y\) indices. Empty children have only empty
descendants. The resulting record \(T\) determines \(S\), since the
union of its level-one intervals is \(S\). Given \(W=(X,Y)\), the
canonical path fixes all potential intervals.
The nonempty children of a given parent have distinct starts, so
each recorded child can be identified recursively from its start.

We compare the conditional law of \(T\) given \(W\) to a reference
law \(R\) independent of \(W\). To avoid a charge of \(\log(1/s_j)\)
for each success we make successes rare under \(R\) as well.
When listing level-\(j\) children in a parent of length \(L\), put \(M=M_j\), \(s=s_j\). At each of the \(L\)
possible starts, independently make a mark with probability \(s/M\).
At each mark choose a length independently with law
\[
             R_M(a)=M^{-1}(1-1/M)^{a-1},\qquad a\ge1 .
\]
Use the same rule recursively, stopping at the first invalid list
(for instance, overlapping intervals). Assign all invalid outcomes to
a cemetery state. On any genuine record, the reference probability
is the product of the local factors, without renormalization.

Given \(W\) and the preceding levels, a genuine nonempty child of an
active parent is selected with probability \(s\), independently of its
siblings. On success the log likelihood ratio for its start is
\(\log(s/(s/M))=\log M\), and the known length \(a\) costs at most
\(\log M+2a/M\). Here we used \(-\log(1-1/M)\le2/M\). On failure the contribution
is \(\log((1-s)/(1-s/M))\le0\). Each
other site contributes at most \(-\log(1-s/M)\le2s/M\).
If there are \(r_+\) potential nonempty children, the expected
conditional log likelihood ratio is therefore at most
\[
                       2s r_+\log M+4sL/M .
\]
At this level the potential parents have total \(X\) length at most
\(m\) and at most \(n/M\) children in all. Conditional on \(W\),
each nonempty parent is recorded with probability \(d_{j+1}\),
including the root with probability one. Thus the level contributes
at most \(Cnd_j\log(eM_j)/M_j\), since \(s_jd_{j+1}=d_j\).
Summing the expected log likelihood contributions over levels and using
\[
 \E\,\KL(\law(T\mid W)\Vert R)
       =\MI(T;W)+\KL(\law(T)\Vert R)\ge\MI(S;W)
\]
proves \eqref{eq:mask}. The size bound in \eqref{eq:two} follows
by summing the inclusion probabilities of the original positions.

\subsection{A mixture estimate}
Suppose a construction has already been chosen, possibly with no
levels. Let \(b\mid n\) be a multiple of its largest length, or of
\(B\) if there are no levels. Add an outer level of length \(b\) with
success probability \(s=2^{-6b}\). Sample a \(b\)-block uniformly
from the partition. Write \(p\) for its input law and \(q\) for
its output law under the old construction. On failure of the new
coin the block is unchanged, and on success all previous selections
apply. Its new output law is therefore \(p_s=(1-s)p+sq\).

Convexity of \(J_b\) alone would give a coefficient of \(s\) in
front of \(J_b(q)\). We need a strict improvement that survives
division by the new selection probability. We obtain it by keeping
the entropy gained from mixing the two laws.

\begin{lemma}\label{lem:mix}
With these laws,
\begin{equation}\label{eq:mix}
       J_b(p_s)-J_b(p)\le s\left[\tfrac12 J_b(q)+C\log(eb)\right].
\end{equation}
\end{lemma}
\begin{proof}
Expanding the entropies gives the exact identity
\begin{align*}
 J_b(p_s)-J_b(p)
  &=s[J_b(q)-J_b(p)]\\
  &\quad -(1-s)\KL(p\Vert p_s)-s\KL(q\Vert p_s).
\end{align*}
Since \(\E_p|x|\le mb/n\le2b\), \eqref{eq:Jlower} bounds
\(-J_b(p)\) by \(C\log(eb)\). It therefore suffices to prove
\(\KL(q\Vert p_s)\ge\tfrac12 J_b(q)-C\log(eb)\).

To this end choose
\[
                F=\min\{2^{6b},\sqrt{q/u_b}\}.
\]
Without the truncation \(\E_q\log F\) would be exactly
\(\tfrac12 J_b(q)\). The truncation ensures \(s\E_qF\le1\).
For \(t>0\), \(u_b\{F>t\}\le t^{-2}\), so Lemma~\ref{lem:pool} gives
\(p\{F>t\}\le C\sqrt b/t\). Integrating from \(1\) to \(2^{6b}\)
shows \(\E_pF\le1+Cb^{3/2}\). Since \(s\E_qF\le1\),
\(\log\E_{p_s}F\le C\log(eb)\). The cap is inactive for
\(|x|\le11b\), because \(q/u_b\le2^{b+|x|}\). By
\eqref{eq:tail}, the loss in the expectation of the logarithm is
exponentially small. Thus
\[
       \E_q\log F\ge\tfrac12 J_b(q)-Ce^{-cb}.
\]
Comparing \(q\) with the probability proportional to \(F p_s\), which
is positive on the support of \(q\), gives
\[
 \KL(q\Vert p_s)\ge\E_q\log F-\log\E_{p_s}F
                   \ge\tfrac12 J_b(q)-C\log(eb).
\]
Combining this bound with the identity above proves \eqref{eq:mix}.
\end{proof}

\subsection{From a sampled block to the whole pair}
Let \(J_{\rm old}\) and \(J_{\rm new}\) denote \(J_n\) for the joint
output before and after adding the outer level. With \(d\) the old
density we claim
\begin{equation}\label{eq:halving}
 \frac{J_{\rm new}}{sdn}
 \le \frac12\,\frac{J_{\rm old}}{dn}
       +C\,\frac{\log(eb)}{bd}+C\,\frac{\log(en)}{dn}.
\end{equation}

The blocks cut out by the path can be dependent. To account for
this dependence we compare the joint law with a product of copies
of the \emph{averaged} block law. Data processing will control the
change in divergence from that product.

Put \(a=n/b\). Let \(A_1,\ldots,A_a\) be the successive input pairs of
\(b\)-cell blocks, \(C_1,\ldots,C_a\) the new output pairs and \(E\)
the two horizontal end words. On input and output the list including
\(E\) determines the full pair by concatenation. Conversely, by
Lemma~\ref{lem:edit} the canonical path of the full pair recovers
the list in either case. Thus the entropy of each full pair equals
that of its list.

Given the input list, each \(A_j\) is transformed by the same
stochastic kernel using private coins, and \(E\) is unchanged. Indeed,
the subpath determined by \(A_j\) recovers the basic cell boundaries
needed for all the inner levels. This holds on the support of the
sampled law, which suffices to define the kernel also on independent
samples from \(p\). The kernel sends \(p\) to \(p_s\), even though
the individual block laws may differ from their average. Applying it
independently to the blocks gives, by data processing,
\begin{align*}
 &\KL\big(\law(E,C_1,\ldots,C_a)\,\big\Vert\,\law(E)\otimes p_s^{\otimes a}\big)\\
 &\qquad\le
 \KL\big(\law(E,A_1,\ldots,A_a)\,\big\Vert\,\law(E)\otimes p^{\otimes a}\big).
\end{align*}
The sum of the input cross entropies against \(p\) is \(a\Ent(p)\)
because \(a^{-1}\sum_j\law(A_j)=p\). The same identity holds on
output with \(p_s\). Consequently
\[
 \Ent(E,C_1,\ldots,C_a)-\Ent(E,A_1,\ldots,A_a)
                        \ge a[\Ent(p_s)-\Ent(p)] .
\]
The expected change in the total length of the first word is
\(a(\E_{p_s}|x|-\E_p|x|)\), since the two end words are unchanged.
Subtracting the entropy change from this length change times
\(\log 2\), and using \(J_n(\law(X,Y))=0\), gives
\begin{equation}\label{eq:whole}
                    J_{\rm new}\le a[J_b(p_s)-J_b(p)].
\end{equation}
For the old output, subadditivity and concavity bound the joint
entropy by \(\Ent(E)+a\Ent(q)\). Encoding the two end lengths and
then their letters gives
\(\Ent(E)\le 2\log(m+1)+\E|E|\log2\), where \(|E|\) is their total
length. Hence \(aJ_b(q)\le J_{\rm old}+2\log(m+1)\). We conclude
from \eqref{eq:whole} and Lemma~\ref{lem:mix} that
\[
 J_{\rm new}\le s\left[\tfrac12 J_{\rm old}
                 +\log(m+1)+Ca\log(eb)\right].
\]
Division by \(sdn\) proves \eqref{eq:halving}. In particular the
error after division is independent of the new probability \(s\).

\begin{proof}[Proof of Proposition~\ref{prop:thin}]
Start by copying every basic block. Then \(d=1\), and
\(J_{\rm old}/n\le4\log 2\) since \(|X'|\le m+n\).
Fix \(H\ge1\) with \(2^{-H}4\log 2<\chi/2\). At step \(j\), the
previous probabilities and \(d=\prod_{i<j}s_i\) are already fixed.
Take \(b=M_j\) a sufficiently large permitted multiple that
\[
 C\frac{\log(eb)}{bd}\le\min\{\chi/8,\,2^{-j}\omega\}
\]
for the constants in \eqref{eq:mask} and \eqref{eq:halving}. Then
set \(s_j=2^{-6b}\). This order of choice is possible because the
error does not involve \(s_j\). After the finitely many choices take
\(n\) a large enough multiple of \(M_H\) that the last error in
\eqref{eq:halving} is below \(\chi/8\) at every step. The geometric
sum of errors is at most \(\chi/2\). For the final density \(d_1\),
\(d_j/d_1=1/\prod_{i<j}s_i\), giving the other information bound by
\eqref{eq:mask}. The first length \(M_1\) can be arbitrarily large.
\end{proof}

\section{Restoring the uniform marginal}\label{sec:restore}

Theorem~\ref{thm:couple} requires a uniform first marginal of fixed
length. The edited word \(X'\) may have a different length on each
realization, and even given its length it need not be uniform. We
first construct a uniform word \(U\) of length \(m\) that retains
most of the matches gained by editing. This construction uses \(Y\)
and so could introduce additional dependence. We shall then draw
\(U\) again using only \(X'\). The point of the following deletion
bound is that its expectation is unchanged by this second step.

For words of possibly different lengths put
\[
                    d_-(x,z)=|x|-L(x,z).
\]
This is the least number of deletions from \(x\) that leave a
subsequence of \(z\). Two subsequences of an intermediate word of
length \(a\), of lengths \(r\) and \(s\), share at least \(r+s-a\)
positions in that word. It follows that \(d_-\) satisfies the
triangle inequality and that
\begin{equation}\label{eq:delete}
                  L(U,Y)\ge L(X',Y)-d_-(X',U).
\end{equation}
Indeed, of the positions of \(X'\) used to match \(Y\), at most
\(d_-(X',U)\) are lost on restricting to a longest common subsequence
of \(X'\) and \(U\). On words of equal length \(d_-\) is at most
the Hamming distance \(\Ham\).

\subsection{A coupling with a gain in expectation}
We use the following special case of Marton's coupling inequality
\cite{Marton}.

\begin{lemma}\label{lem:marton}
A law \(P\) on \(a\) bits can be coupled with \(U_a\) at expected
Hamming distance at most \(\sqrt{a\KL(P\Vert U_a)/2}\).
\end{lemma}
\begin{proof}
Reveal both words successively.
Given the two pasts, use a common uniform random number to generate
a bit of conditional success probability \(p\) under \(P\) given
its own past and a fair bit. The mismatch probability is
\(|p-1/2|\). Its square is at most half the binary divergence from
a fair bit, since that divergence and its derivative vanish at
\(1/2\) and its second derivative is at least four. Sum, using
Cauchy--Schwarz and the chain rule for divergence.
\end{proof}

\begin{proposition}\label{prop:mean}
For every \(\eps>0\) there are \(\Delta>0\) and a positive integer
\(N_0\) such that for all sufficiently large multiples \(n\) of
\(N_0\), uniformly for \(m/n\in K_0\), one can couple \(U\sim U_m\)
and \(Y\sim U_n\) with
\begin{equation}\label{eq:mean}
      \E L(U,Y)\ge G(m,n)+\Delta n,\qquad
      \MI(U;Y)\le\eps\Delta n.
\end{equation}
The constant \(\Delta\) may be required to lie below any prescribed
positive number.
\end{proposition}

\begin{proof}
Use Proposition~\ref{prop:thin} with \(B,\omega,\chi\) to be
chosen at the end of the proof. Our first goal is to couple \(X'\)
with \(U\sim U_m\) so that
\(\E[L(X',Y)-d_-(X',U)]\) exceeds \(M(m,n)\) by a positive multiple
of \(dn\).

There are two obstacles to simply putting the copied letters back
into the original positions. The partition into cells depends on
\(Y\), so the letters of \(Y\) need not be fair conditional on the
partition. Also, knowing which positions of \(X\) were selected
can bias the letters originally there. We use Lemma~\ref{lem:marton}
twice, once for each dependence.

\subhead{Removing the dependence on the partition}
Let \(\pi\) record the two end lengths and the \(X\) lengths assigned
to the \(n/B\) basic blocks of the original pair. These nonnegative
integers sum to \(m\), so
\[
 \Ent(\pi)\le\log\binom{m+n/B+1}{n/B+1}
                 \le C(n/B)\log(eB).
\]
Conditionally on \(X,\pi\), couple \(Y\) with \(Y^*\) of conditional
law \(U_n\) by Lemma~\ref{lem:marton}. Since \(Y\) is independent
of \(X\), averaging and applying Cauchy--Schwarz gives
\begin{equation}\label{eq:ystar}
 \E\Ham(Y,Y^*)\le\sqrt{n\MI(Y;\pi\mid X)/2}
                    \le Cn\sqrt{\log(eB)/B}.
\end{equation}
Toss the selection coins independently \emph{after} this coupling.
Thus the expected number of discrepancies on selected \(Y\) blocks
is \(d\,\E\Ham(Y,Y^*)\), even though the discrepancies can depend on
the partition.

\subhead{Replacing the selected positions}
We first construct an intermediate word of length \(m\). In the
positions of each copied basic block of original \(X\) length \(a\),
use the first
\(\min(a,B)\) letters of its \(Y^*\) block, padding to \(a\) letters
by fresh independent bits. Leave all other positions of \(X\)
unchanged. Call the resulting length-\(m\) word \(\widetilde X\).
Conditional on \(X,\pi\) and the coins, its letters in \(S\) have
law \(U_{|S|}\). The set \(S\) is itself determined by \(\pi\) and
the coins, so this is still true conditional on \(S,X_{S^c}\).

Uniform letters on \(S\) do not by themselves give the desired
joint law with the unselected letters. Conditional on \(S,X_{S^c}\),
couple \(\widetilde X_S\) to the conditional law of \(X_S\) by
Lemma~\ref{lem:marton}, keeping the complement unchanged. Such a coupling can be added to the variables
already drawn by sampling its second coordinate given the first.
Call the new word \(U\). Its conditional law given \(S,X_{S^c}\)
agrees with that of \(X\) given the same data, hence \(U\sim U_m\).
For each fixed set of positions the chain rule splits divergence
into the part on its complement and the conditional part on the set.
Averaging gives
\[
 \E\KL(\law(X_S\mid S,X_{S^c})\Vert U_{|S|})
       \le\E\KL(\law(X\mid S)\Vert U_m)=\MI(S;X).
\]
By Cauchy--Schwarz and \eqref{eq:two},
\begin{equation}\label{eq:xtilde}
   \E\Ham(\widetilde X,U)\le
    \sqrt{\E|S|\cdot\MI(S;X)/2}\le dn\sqrt\omega .
\end{equation}

\subhead{The retained score}
In a copied block with \(a>0\), the output in \(X'\) consists of
letters \(j+1,\ldots,B\) of the original \(Y\) block, in the notation
of \eqref{eq:lead}. Keep those with indices at most \(\min(a,B)\)
that agree with \(Y^*\). The number deleted from this output is at
most \((B-a)_+\) plus the Hamming discrepancy \(D\) in the \(Y\)
block. Since the new score there is \(B-j\), the gain after deletions
is at least
\[
             \min(a,B)-S_0-j\ind_{\{a>0\}}-D.
\]
The bound also holds for \(a=0\), when both segment scores are zero.
Concatenating the retained subsequences gives a common subsequence
of \(X'\) and \(\widetilde X\). No deletion is needed on unselected
blocks or on the two end runs. Index the basic blocks by \(r\),
and write \(a_r,S_{0,r},j_r,D_r\) for the preceding quantities.
Since the edited path is optimal, its score is the sum of the new
segment scores. Thus
\[
 L(X',Y)-d_-(X',\widetilde X)
 \ge L(X,Y)+\sum_{r\ \text{copied}}\big[
 \min(a_r,B)-S_{0,r}-j_r\ind_{\{a_r>0\}}-D_r\big].
\]
The coins select each summand with probability \(d\) independently
of its value. By \eqref{eq:spare}, the expected sum of the first
two terms over all \(n/B\) blocks is at least \(4\beta n\). Here
we use the canonical path with vertices at cell boundaries, allowing
the two end runs as in Lemma~\ref{lem:sample}. The expected loss
from initial vertical steps is at most \(2n/B\) by \eqref{eq:lead},
and \(\sum_r D_r=\Ham(Y,Y^*)\). Finally
\(d_-(X',U)\le d_-(X',\widetilde X)+\Ham(\widetilde X,U)\).
Equations~\eqref{eq:ystar} and \eqref{eq:xtilde} now give
\begin{equation}\label{eq:retained}
 \begin{aligned}
 &\E[L(X',Y)-d_-(X',U)]\\
 &\qquad\ge M(m,n)+dn
     \left[4\beta-\frac2B-C\sqrt{\frac{\log(eB)}B}-\sqrt\omega\right].
 \end{aligned}
\end{equation}

\subhead{Using only the edited word}
So far \(U\) was constructed with access to \(Y\). Retain the law
of \((X',Y)\) and draw \(U\) anew from the preceding conditional law
given \(X'\) alone. This preserves the two pair laws
\((X',Y)\) and \((X',U)\), and hence both expectations on the left
of \eqref{eq:retained}. It also preserves \(U\sim U_m\). Now
\(Y\to X'\to U\) is a Markov chain. Since \(Y\sim U_n\), expanding
\eqref{eq:J} gives, with \(A'=|X'|\),
\[
 J_n(\law(X',Y))+\Ent(A')
 =\MI(X';Y)+\E\KL(\law(X'\mid A')\Vert U_{A'}).
\]
Consequently
\[
          \MI(U;Y)\le\MI(X';Y)\le\chi dn+\log(3n+1),
\]
using \(A'\le m+n\).

\subhead{Choice of parameters}
Choose \(B\) large enough for \eqref{eq:spare} and so that the two
\(B\)-dependent losses in \eqref{eq:retained} sum to at most \(\beta\).
Take \(\sqrt\omega\le\beta\) and \(\chi=\eps\beta/2\), then choose the
levels by Proposition~\ref{prop:thin}. With \(N_0=M_H\) and
\(\Delta=\beta d\), the uniform approximation \eqref{eq:shape}
absorbs at most \(\Delta n\) of the gain for all large permitted \(n\).
The logarithmic term is at most \(\eps\Delta n/2\) there. This proves
\eqref{eq:mean} by \eqref{eq:delete}.
\end{proof}

\subsection{From a mean gain to a gain with high probability}
Proposition~\ref{prop:mean} gives a mean gain at lengths subject
to a divisibility condition. We use one fixed admissible length
and concatenate independent copies of the coupling. Concentration
of their total score gives the exponential probability bound, and
the unused letters absorb the rounding errors.

\begin{proof}[Proof of Theorem~\ref{thm:couple}]
Take \(K_0\) containing \(\{1/z:z\in\mathcal K\}\) in its interior
and apply Proposition~\ref{prop:mean} with \(\eps=\eta/64\). Fix one
sufficiently large permitted \(N\) such that \(1/N\le\Delta/8\)
and \(\lfloor N/z\rfloor/N\in K_0\) for every \(z\in\mathcal K\).
Given \(v/k\in\mathcal K\), put
\[
                 m=\lfloor kN/v\rfloor,\qquad a=\lfloor v/N\rfloor .
\]
Concatenate \(a\) independent pairs from \eqref{eq:mean} of lengths
\(m,N\), and append independent fair letters to reach \(k,v\).
Both marginals are uniform, and by additivity and data processing the
information cost is at most \(\eps\Delta v\).

The sum of the block scores, each in \([0,N]\), is at least
\(aG(m,N)+3a\Delta N/4\) except with probability \(e^{-c_2a}\)
by \eqref{eq:bd}. The concatenated score dominates the sum. Also
\[
 G(k,v)\le aG(m,N)+(k-am)+(v-aN)\le aG(m,N)+a+3N,
\]
because \(k-am\le a+(k/v)(v-aN)\) and \(k/v<2\). Since \(N\) is
fixed and \(a\ge v/N-1\), the gain over \(G(k,v)\) is at least
\(\Delta v/2\) for all sufficiently large \(v\) on this event. Set
\(g=\Delta/32\). As \(k/2<v<2k\), the gain exceeds \(4gk\), the
cost is at most \(\eta gk\), and the error is at most \(e^{-c_1k}\)
for some \(c_1>0\) independent of the ratio.
\end{proof}

\section{Simultaneous estimates for many pieces}\label{sec:tests}

Return to two words of length \(n\). In this section and the next,
\(m\) denotes the number of alternative pieces of \(Y\). We shall
first show that a single fresh block can exploit a collection of
independent pieces. We then allow the pieces to be selected within
prescribed windows, subject only to the ordering imposed by a path.
The conclusion, Lemma~\ref{lem:pass}, is a deterministic implication
from the resulting estimates to a high density of exceptional starts.

Fix \(\rho,\tau\) from Proposition~\ref{prop:price}. Apply
Theorem~\ref{thm:couple} on \(\band\) with fixed \(\eta>0\) and
\(0<g\le\tau\). Let \(m,k\to\infty\) subject to
\begin{equation}\label{eq:budget}
          \eta gk\le(\log m)/128 .
\end{equation}
In particular \(k=O(\log m)=o(m^4)\).

\subsection{One replacement against independent pieces}
We allow a fraction of the pieces to be discarded, since a path may
have an atypical score on some blocks. For a fixed collection of
\(p\) pieces call a replacement word successful if its score on at
least one piece exceeds the corresponding independent mean by
\(3gk\) or more.

\begin{lemma}\label{lem:many}
Let \(m/2\le p\le m\) and \(v_l/k\in\band\) for \(1\le l\le p\).
For independent \(V_l\sim U_{v_l}\), except with probability
at most \(e^{-c_3kp}\), one has
\begin{equation}\label{eq:cover}
 \Prob_{W\sim U_k}\left\{
      \max_{1\le l\le p}\big[L(W,V_l)-M(k,v_l)\big]\ge3gk
                      \right\}\ge\tfrac12 .
\end{equation}
Here \(c_3>0\) is uniform over the lengths for all sufficiently large
\(m,k\). Whenever \eqref{eq:cover} holds, the expectation of this
maximum in \(W\) is at least \(3gk-\sqrt{k\log(2)/2}\).
\end{lemma}
\begin{proof}
There are two probability spaces in \eqref{eq:cover}. We seek a
lower bound on the \(U_k\)-measure of successful words, with an
exceptional probability exponentially small in \(kp\) over the
choice of the pieces. We first use the coupling to show that most
words are successful on average over the pieces. To get the required
exponent, we shall then bound the influence of each piece separately.

\subhead{The mass of successful replacements}
Write \(q_v\) for the density of \(Q_{k,v}\) relative to
\(P_v=U_k\otimes U_v\). Retain the part
\[
 \psi_v(w,y)=q_v(w,y)
  \ind_{\{q_v(w,y)\le\sqrt m,\ L(w,y)\ge M(k,v)+4gk\}} .
\]
On the set \(q_v>\sqrt m\), \(\log q_v>(\log m)/2\).
Since \(x\log x\ge-1/e\), \eqref{eq:info} yields
\[
 Q_{k,v}\{q_v>\sqrt m\}
       \le \frac{2(\eta gk+1/e)}{\log m}.
\]
Equations~\eqref{eq:budget}, \eqref{eq:gain} and \(M\le G\) therefore
give, for large \(m,k\),
\begin{equation}\label{eq:psi}
 \E_{P_v}\psi_v\ge 15/16,\qquad
 \E_{U_v}\psi_v(w,V)\le1,\qquad \E_{U_k}\psi_v(W,y)\le1 .
\end{equation}
The last two inequalities hold for every \(w\) and every \(y\).
Indeed, before truncation the integral of the density in either
coordinate is identically one, by uniformity of the other marginal.

For fixed \(w\) set \(F(w)=p^{-1}\sum_{l=1}^p\psi_{v_l}(w,V_l)\)
and \(\bar F(w)=\E F(w)\). By independence and
\(\psi_v^2\le\sqrt m\,\psi_v\), \(\Var F(w)\le\sqrt m/p\).
Since \(\bar F\le1\), we have
\begin{equation}\label{eq:frac}
 \E\int|1-F|\,dU_k
     \le \int(1-\bar F)\,dU_k+(\sqrt m/p)^{1/2}\le1/8
\end{equation}
for large \(m\).

In particular most \(w\) have \(F(w)>0\) on average over the
pieces. Any such \(w\) beats the mean by at least \(4gk\) on some
piece.

\subhead{Concentration over the pieces}
A single piece might be responsible for many successes. We obtain a
lower bound on the success probability by assigning fractional weights
to the pieces, with no one piece receiving more than \(1/p\) of the
total available mass. We also smooth the score threshold over an
interval of length \(gk\). Let \(\varphi\) be zero on
\((-\infty,3gk]\), one on \([4gk,\infty)\), and linear between.
For \(\mathbf V=(V_1,\ldots,V_p)\) define
\[
 \Phi(\mathbf V)=\sup_{a}\E_{W\sim U_k}\sum_{l=1}^p
        a_l(W)\varphi\big(L(W,V_l)-M(k,v_l)\big),
\]
where the supremum is over all nonnegative functions satisfying
\[
       \sum_l a_l(w)\le1\quad\text{for every }w,\qquad
       \E_W a_l(W)\le1/p\quad\text{for every }l .
\]
The first constraint bounds \(\Phi\) above by the probability in
\eqref{eq:cover}. The second bounds its oscillation under a change
of one bit of \(V_l\) by \(1/(pgk)\), first for each admissible
choice of weights and then for their supremum.
For each realization take
\[
           a_l(w)=\frac{\psi_{v_l}(w,V_l)}{p\max(1,F(w))}.
\]
They meet both constraints by construction and \eqref{eq:psi}.
Positive weights occur only where \(\varphi=1\), and they sum
pointwise to \(\min(1,F(w))\). Thus
\(\Phi\ge\int\min(1,F)\,dU_k\), so \(\E\Phi\ge7/8\) by
\eqref{eq:frac}. There are at most \(2kp\) independent bits.
Equation~\eqref{eq:bd} bounds \(\Prob\{\Phi<1/2\}\) by
\(e^{-c_3kp}\). Finally the maximum in \eqref{eq:cover} changes
by at most one per bit of the common \(W\). If its mean in \(W\)
is \(3gk-z\) for \(z>0\), then \eqref{eq:cover} and \eqref{eq:bd}
give \(1/2\le e^{-2z^2/k}\). This proves the expectation bound.
\end{proof}

\subsection{Ordered choices in fixed windows}
If the endpoints of the pieces are chosen after reading the words,
we cannot apply Lemma~\ref{lem:many} conditional on those endpoints.
We instead fix larger windows and require the estimate to hold at
most starts for \emph{every} ordered choice of pieces inside the
windows. The order reduces the number of choices enough for a union
bound.

Consider a word \(X^0\) of length \(s\ge m^4\) and \(m\) words
\(Y^1,\ldots,Y^m\) of length \(8s\) each. For \(0\le r\le s-k\)
write \(W_r=X^0_{(r,r+k]}\). If \(V\) is a piece of a \(Y^l\),
call the pair \((W_r,V)\) accurate when, with \(v=|V|\),
\begin{equation}\label{eq:accurate}
 \begin{aligned}
 L(W_r,V)&\le M(k,v)+gk/4,\\
 f_a(V)&\ge M(a,v)-gk/4\qquad(a=h(k),\ell(k)).
 \end{aligned}
\end{equation}

The upper bound on the old score will let us subtract it in the
comparison with a fresh word. The lower bounds on \(f_h,f_\ell\)
will allow us to apply Corollary~\ref{cor:band}.

Fix a residue class of starts \(r\) modulo \(k\), so the blocks
\(W_r\) are disjoint. An \emph{assignment} in \(Y^l\) chooses a
subset of these starts and an interval \((a_r,b_r]\) for each chosen
start, with \(0\le a_r\le b_r\le8s\) and \(b_r\le a_{r'}\) whenever
\(r<r'\). Thus gaps and empty pieces are allowed. Write
\(V_{rl}=Y^l_{(a_r,b_r]}\) for the assigned pieces. We require two
properties of the windows.
\begin{enumerate}
\item[(i)] For every residue, each \(l\), and every such assignment
in \(Y^l\), at most \(s/(16k)\) assigned starts fail
\eqref{eq:accurate}.
\item[(ii)] For every residue and every simultaneous assignment in
all \(m\) words using only lengths \(v\) with \(v/k\in\band\),
call a start eligible if at least \(m/2\) words have an assigned
interval there. At most \(s/(8k)\) eligible starts fail
\eqref{eq:cover} for their assigned pieces.
\end{enumerate}
We say the words \emph{pass the test} if (i) and (ii) both hold.
In (ii) the probability in \eqref{eq:cover} is a deterministic
function of the assigned words. The test permits discarding pieces
after inspecting their scores in (i).

\begin{proposition}\label{prop:test}
For independent uniform \(X^0,Y^1,\ldots,Y^m\) the probability
of failing the test is at most \(e^{-c_4s}\) for some \(c_4>0\),
uniformly for \(s\ge m^4\) and all sufficiently large \(m,k\)
satisfying \eqref{eq:budget}.
\end{proposition}
\begin{proof}
A fixed residue has \(q\le s/k\) full blocks. In a single word the
assignment is specified by the subset and a nondecreasing list of
endpoints in \(\{0,\ldots,8s\}\), padding at unassigned starts by
repeated endpoints. Thus the number of choices is at most
\[
            2^q\binom{8s+2q}{2q}
             \le \exp\big(C(s/k)\log(2k)\big).
\]
For (i), fix an assignment and consider the three centered differences in
\eqref{eq:accurate} separately. If (i) fails for this assignment,
the sum of absolute values for one of the three exceeds \(gs/192\).
For fixed signs the corresponding signed sum is centered, with
oscillations at most one on at most \(9s\) independent letters. Its
upper tail at this threshold is \(e^{-c s}\) or less by \eqref{eq:bd}.
The \(2^q\) sign choices, the interval choices and the factor \(3km\)
are absorbed by decreasing \(c\), since \(\log(2k)/k\to0\) and
\(\log(km)=o(s)\).

For (ii), fix the residue and all \(m\) assignments before sampling
any letters. At each eligible start the assigned pieces are independent
uniform words of the prescribed lengths. Moreover, distinct eligible
starts use disjoint letters, so their failure events are independent. Lemma~\ref{lem:many} bounds the probability
of failure at any one of them by \(e^{-c_3km/2}\). Taking a union
bound over subsets of failing starts gives a bound
\(2^q e^{-c_3ms/16}\) for more than \(s/(8k)\) failures. The logarithm
of the number of assignments is at most \(C(ms/k)\log(2k)=o(ms)\).
Summing over assignments and residues proves the claim.
\end{proof}

\subsection{What a passing test implies}
We now embed the windows in the original pair. A start \(i\) is
exceptional if the length comparison fails there or if resampling
its block would give a large conditional gain. More precisely, put
\[
 \mathcal E=\{0\le i\le n-k:\ i\text{ is irregular at length }k
                       \text{ or } B_k(i)-L_n\ge gk\}.
\]
Conditioning on all letters outside the \(k\)-block of \(X\) gives
\begin{equation}\label{eq:exception}
 \Prob\{B_k(i)-L_n\ge gk\}\le e^{-2g^2k},\qquad
              \E|\mathcal E|=o_*(n),
\end{equation}
by \eqref{eq:bd} and Proposition~\ref{prop:price}. The probability
bound holds for each fixed feasible \(i\). For the expectation bound,
sum over \(i\) and use the estimate for a uniform start in
Proposition~\ref{prop:price}.

If many admissible paths cross windows that pass the test, the next
lemma forces at least half the starts in the common \(X\) window to
belong to \(\mathcal E\). This conclusion concerns a whole interval,
even though the paths are specified by their visits to a single
column.

\begin{lemma}\label{lem:pass}
Suppose \(u\le gk\) and \(s\ge m^4\). Let \(X^0=X_{(i,i+s]}\) and
\(Y^l=Y_{(j_l,j_l+8s]}\) be windows that pass the test. For each
\(l\) suppose there is an admissible path from the origin to
\((n,n)\) passing through \((i,j_l)\) and reaching first coordinate
\(i+s\) before leaving the rectangle
\([i,i+s]\times[j_l,j_l+8s]\) after that vertex.
Then for all sufficiently large \(m,k\),
\begin{equation}\label{eq:dense}
                |\mathcal E\cap[i,i+s)|\ge s/2.
\end{equation}
\end{lemma}
\begin{proof}
On each segment choose, in order, one vertex at every first coordinate.
For each residue the pieces of \(Y^l\) between chosen vertices at
\(i+r\) and \(i+r+k\) form an allowed assignment. Summing (i) over
residues gives at most \(s/16\) inaccurate starts per path. There
are therefore at most \(ms/16\) inaccurate pairs of a path and a
start. At most \(s/8\) starts can have fewer than \(m/2\) accurate
paths.

At each remaining regular start, all accurate pieces have ratios
in \(\band\) by Corollary~\ref{cor:band}, since \(u\le gk\le\tau k\)
and \(g/4\le\tau\). Keep just these pieces
at such starts, dropping all other assignments. By (ii), summed over
residues, at most another \(s/8\) starts fail \eqref{eq:cover}. At
a surviving regular start put \(a=i+r\) and write \(X=AW_rB\).
For every fresh \(W\), keep the exterior of each retained path and
optimize its segment. Its old segment score was bounded above by
\(L(W_r,V_{rl})\). Thus
\[
 L(AWB,Y)\ge L_n-u-gk/4+
       \max_l\{L(W,V_{rl})-M(k,|V_{rl}|)\}.
\]
The maximum is taken with the \emph{same} word \(W\) on every path.
Taking expectation only in \(W\) and using Lemma~\ref{lem:many}
shows that
\[
       B_k(a)-L_n\ge -u-gk/4+3gk-\sqrt{k\log(2)/2}\ge gk
\]
for large \(k\). Thus all surviving starts, including the irregular
ones, belong to \(\mathcal E\). At most \(k\) positions at the right
end do not fit a full block. Since \(k=o(s)\), the result follows.
\end{proof}

\section{Locating the windows of near-optimal paths}\label{sec:geometry}

Proposition~\ref{prop:test} bounds the probability of failure in
\emph{prescribed} windows by \(e^{-c_4s}\). To apply
Lemma~\ref{lem:pass} we must choose the windows using the accessible
sets. A direct sum over the \(m\) starting cuts in \(Y\) could cost
a factor of order \(n^m\), whereas \(s\) need not grow with \(n\).

We bound the number of columns with failing windows collectively.
At each column with sufficiently many accessible cuts we choose a
scale \(s\) that serves two purposes. It gives \(m\) disjoint
windows in \(Y\), and it allows us to cover all accessible cuts
by \(m\) intervals of length \(O(s)\). To count the possible
locations at successive columns we move an admissible path from
one column back to the preceding one. The cover there restricts
where the new windows can start. Only the first column requires
an unrestricted choice of cuts.

Two geometric estimates are needed. Lemma~\ref{lem:move} bounds
the displacement of a path between columns. Lemma~\ref{lem:visit}
bounds how often a given cut of \(Y\) can be used, so that from
many failing columns we can extract a family of disjoint windows.
We retain the assumptions on \(m,k,g,\eta\) from
Section~\ref{sec:tests}.

\subsection{Displacement along paths}
A long run of skipped letters in a canonical path must be constant
as long as a letter remains in the other word. We quantify this
restriction by counting transitions, i.e., changes between consecutive
letters. For a word \(x\) and a cut \(j\), define \(R_x(j)\) as the least
integer \(H\ge1\) such that every interval of length \(a\ge H\)
immediately to the left or right of \(j\), when it fits in \(x\),
has at least \(a/4\) transitions. For a fair word the transition
indicators are independent, as in Lemma~\ref{lem:pool}. A binomial
bound and summation over lengths give absolute \(C,c>0\) such that
\begin{equation}\label{eq:R}
                 \Prob\{R_x(j)>z\}\le Ce^{-cz}
\end{equation}
uniformly in the length and in a fixed cut \(j\).

Fix \(u\ge0\) and abbreviate \(A_i=A_i(u)\). We identify column
\(i\) with the vertical line through the cut \(i\) of \(X\).
Call it \emph{interior} if \(0<i<n\) and \(A_i\) contains neither
\(0\) nor \(n\). At an interior column an admissible path has
letters of \(Y\) available in both directions.

\begin{lemma}\label{lem:move}
For \(j\in A_i\) one can choose an admissible path through \((i,j)\)
which, in either direction to a column \(i'\) at distance \(h=|i'-i|\),
reaches a vertex \((i',j')\) with
\begin{align}
 |j'-j|&\le\max\{8h,R_Y(j)\},\label{eq:upmove}\\
 |j'-j|&\ge h/8\quad\text{if }i'\text{ is interior and }h\ge R_X(i).
       \label{eq:downmove}
\end{align}
In particular \(j'\in A_{i'}\).
\end{lemma}
\begin{proof}
Starting at \((i,j)\), follow the canonical path on the suffixes
in the forward direction. In the backward direction do the same
on the reversed prefixes. Reversing the latter path and joining
the two gives a path of score \(H_i(j)\), hence an admissible
one. In either direction stop as soon as \(h\) letters of \(X\)
have been used, stopping at once if \(h=0\).
Write \(v=|j'-j|\). Before each step using a letter of \(X\),
vertical steps can skip only the complement of that letter. The
intervening \(Y\) word is therefore a concatenation of at most \(h\)
constant stretches and at most \(h\) single matched letters. It has
at most \(2h\) transitions. If \(v\ge R_Y(j)\), this implies \(v\le8h\).

When the destination is interior, the path cannot have exhausted the
available \(Y\) letters in the chosen direction. All horizontal
stretches thus face a letter of \(Y\) and are constant. The intervening
\(X\) word breaks into at most \(v+1\) such stretches and at most
\(v\) single matched letters. It has at most \(2v\) transitions,
giving the other inequality. Every visited vertex belongs to the
same admissible path.
\end{proof}

\subsection{Repeated visits to a cut}
A set of integers is \(D\)-separated if all distinct elements have
distance at least \(D\).

Suppose the same cut \(j\) is accessible at many columns. Moving
from those columns to a single one by Lemma~\ref{lem:move} produces
new accessible cuts there. The two displacement bounds imply that
columns at sufficiently different distances give well-separated
cuts. We use this observation recursively.

\begin{lemma}\label{lem:visit}
Let \(D,H,M\ge1\) be integers and \(R_Y(j)\le H\).
Let \(S\) be a set of interior columns \(i\) such that \(R_X(i)\le H\),
\(j\in A_i\), and \(A_i\) contains no \(D\)-separated set of size
\(M\). Then
\begin{equation}\label{eq:visit}
                 |S|\le C_0^M(D+H+1)
\end{equation}
for an absolute constant \(C_0\).
\end{lemma}
\begin{proof}
Starting with \(S\), recursively subdivide any part of diameter
\(T>64(D+H+1)\). Divide its convex hull into \(512\) equal
subintervals, assigning boundary points to just one subinterval,
and keep the nonempty parts. Each child has diameter at most
\(T/512\).

Fix \(i\in S\) and follow the nested parts containing it. In each
part that was subdivided, one of the two extreme columns \(i'\)
has distance between \(T/2\) and \(T\) from \(i\).
Starting from \((i',j)\), apply Lemma~\ref{lem:move} to reach column
\(i\). Since \(T/2>H\) and \(i\) is interior, the resulting cut
in \(A_i\) lies at a distance from \(j\) in \([T/16,8T]\). The next splitting diameter is at most \(T/512\),
so the gap between these ranges is at least
\(T/16-8T/512>D\). Thus a branch with \(M\) splits would give \(M\)
separated candidates at the \emph{same} column \(i\), a contradiction.
There are at most \(512^{M-1}\) terminal parts, each containing at
most \(64(D+H+1)+1\) columns. This gives \eqref{eq:visit}.
\end{proof}

\subsection{Choosing a scale at a column}
Set \(B_*=m^4\), the minimum window length allowed in
Proposition~\ref{prop:test}. Call a column \(i\) \emph{large} if
\begin{equation}\label{eq:large}
                       |A_i|>m(64B_*+1).
\end{equation}
A maximal \(32B_*\)-separated subset covers \(A_i\) by intervals of
radius \(32B_*\), so there are at least \(m+1\) separated points.
Let \(s=s(i)\) be the largest integer for which \(A_i\) contains
\(m+1\) points separated by \(32s\). Then
\begin{equation}\label{eq:scale}
 B_*\le s\le\frac{n}{32m},\qquad
 A_i\text{ has no }64s\text{-separated subset of size }m+1.
\end{equation}
Among the \(m+1\) points at most one is larger than \(n-8s\).
Choose \(m\) of the others, \(j_1,\ldots,j_m\). Their forward windows
of length \(8s\) in \(Y\) are disjoint. Also choose a maximal
\(64s\)-separated subset of \(A_i\), repeating a member if necessary
to obtain a list \(z_1,\ldots,z_m\). Then
\begin{equation}\label{eq:covercenters}
                 A_i\subseteq\bigcup_{l=1}^m[z_l-64s,z_l+64s].
\end{equation}
Fix any deterministic rule for these choices. We record the \(2m\)
cut positions as a tuple, the first \(m\) for testing and the others
for describing later tuples.

If \(i+s\le n\) and \(R_Y(j_l)\le s\) for every \(l\), then
Lemma~\ref{lem:move} gives, for each \(l\), an admissible path from
\((i,j_l)\) to column \(i+s\) with vertical displacement at most
\(8s\). Monotonicity keeps the segment inside its rectangle. This is the
configuration in Lemma~\ref{lem:pass}, illustrated in
Figure~\ref{fig:windows}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
 \draw[-{Stealth[length=4pt]}] (0,0)--(9.3,0) node[right] {\(X\)};
 \draw[-{Stealth[length=4pt]}] (0,0)--(0,4.55) node[above] {\(Y\)};
 \draw[densely dashed,thin] (2.4,0)--(2.4,4.44) (7.1,0)--(7.1,4.44);
 \node[below] at (2.4,0) {\(i\)};
 \node[below] at (7.1,0) {\(i+s\)};
 \foreach \h/\a in {0.53/1,1.94/2,3.35/3}{
  \fill[black!6] (2.4,\h) rectangle (7.1,\h+0.9);
  \draw[thin,black!55] (2.4,\h) rectangle (7.1,\h+0.9);
  \draw[thin,dotted] (0,\h)--(2.4,\h);
  \node[left] at (0,\h) {\(j_{\a}\)};
  \fill (2.4,\h) circle (1.45pt);
 }
 \draw[decorate,decoration={brace,amplitude=3pt}] (7.26,4.25)--(7.26,3.35)
      node[midway,right=4pt] {\(8s\)};
 \begin{scope}[xshift=2.4cm]
   \draw[thick] (0,.53)--(.6,.53)--(1,.64)--(1.9,.64)--(1.9,.81)
     --(2.7,.81)--(3.7,1.09)--(4.7,1.09);
   \draw[thick] (0,1.94)--(0,2.08)--(.9,2.08)--(1.65,2.29)
     --(2.9,2.29)--(2.9,2.43)--(3.8,2.43)--(4.7,2.68);
   \draw[thick] (0,3.35)--(1.2,3.68)--(2.35,3.68)--(3,3.86)
     --(3.6,3.86)--(3.6,4.02)--(4.7,4.02);
 \end{scope}
\end{tikzpicture}
\caption{Three possible segments across one \(X\) interval, drawn
schematically. A single test uses the \(s\) letters of \(X\) and all
three disjoint intervals of \(Y\). The gaps between the rectangles
are compressed. The paths may differ outside the rectangles.}
\label{fig:windows}
\end{figure}

\subsection{Discarding exceptional locations}
Among the large columns, restrict attention to interior columns
with \(R_X(i)\le B_*\) and \(i+s(i)\le n\).
The boundary and the other excluded columns will be handled in
Section~\ref{sec:finish}. Among the restricted columns of scale \(s\)
discard any column for which some \(j\in A_i\) has \(R_Y(j)>s\).
We require the bound for all candidates, since the centers will
also be used to count possible choices.

For a fixed \(j\) with \(R_Y(j)>s\), Lemma~\ref{lem:visit} with
\(D=64s,\ M=m+1,\ H=R_Y(j)\) bounds the number of these columns
visiting \(j\) by \(C_5^m(s+R_Y(j))\), by \eqref{eq:scale}.
Consequently, by \eqref{eq:R} the expected number discarded over
all scales is at most
\begin{equation}\label{eq:discard}
 (n+1)\sum_{s\ge m^4} C_5^m
 \sup_j\E[(s+R_Y(j))\ind_{\{R_Y(j)>s\}}]=o(n)
 \quad(m\to\infty).
\end{equation}
This bound is uniform in \(n\ge1\) and in the tolerance \(u\).
Indeed the expectation is bounded by \(C e^{-c s}\) with a
possibly smaller \(c>0\). Call the remaining columns \emph{retained}.

\begin{proposition}\label{prop:adapt}
The expected number of retained columns failing the test of
Section~\ref{sec:tests} at their selected windows is \(o(n)\) as
\(m,k\to\infty\) subject to \eqref{eq:budget}, uniformly in \(n\ge1\)
and \(u\).
\end{proposition}
\begin{proof}
Fix an integer scale \(s\ge m^4\). We first extract columns with
disjoint windows and count the descriptions of such a family that
can occur for any realization of \(X,Y\). We shall then sum over
these deterministic descriptions, imposing only the failure of
the indicated tests. This order of argument avoids conditioning
on the choice of the windows.

\subhead{Overlapping windows}
By Lemma~\ref{lem:visit} with \(H=s,\ D=64s,\ M=m+1\), any given
cut \(j\) belongs to \(A_i\) for at most \(C_6^m s\) retained columns
of scale \(s\). Indeed, if there is such a column then \(R_Y(j)\le s\).
For a fixed column, its \(X\) window overlaps those of at most \(2s\)
columns, including itself. Any conflicting \(Y\) window must start
within \(8s\) of one of its \(m\) chosen cuts. There are at most
\(m(16s+1)\) possible starts, each used by at most \(C_6^m s\)
columns. Greedily selecting a column and removing its conflicts thus
extracts from any collection a fraction at least \(1/(C_7^m s^2)\)
with mutually disjoint \(X\) windows and mutually disjoint \(Y\)
windows. The auxiliary centers play no role in disjointness.

\subhead{Counting disjoint descriptions}
A description specifies \(r\ge1\) retained columns
\(i_1<\cdots<i_r\) of this scale and their \(2m\)-tuples of cuts.
We count only descriptions with disjoint windows in each word. For \(a\ge2\) let \(h_a=i_a-i_{a-1}\). Every
coordinate \(j\) of the tuple at \(i_a\) belongs to \(A_{i_a}\)
and satisfies \(R_Y(j)\le s\). By moving backwards as in
Lemma~\ref{lem:move} we find \(j'\in A_{i_{a-1}}\) with
\(|j-j'|\le\max(8h_a,s)\). By \eqref{eq:covercenters} some center
\(z\) of the preceding tuple satisfies \(|j'-z|\le64s\). Thus
\[
              |j-z|\le\max(8h_a,s)+64s\le65s+8h_a .
\]
Given the previous tuple, there are at most
\([C m(s+h_a)]^{2m}\) possible next tuples. For the first tuple
the same bound holds with \(h_1=n+1\), simply by counting all cuts.

The number of descriptions that can occur on \emph{any} pair of
words is therefore bounded by
\begin{equation}\label{eq:descriptions}
 \binom{n+1}{r}\max_{(i_a)}
       \prod_{a=1}^r[Cm(s+h_a)]^{2m}
 \le [C_8 m s n/r]^{3mr}.
\end{equation}
Indeed \(\sum_a h_a\le2n+1\), so the geometric mean of \(s+h_a\)
is at most \(s+(2n+1)/r\), and \(r\le n\). This counts the positions
needed by the tests without encoding the paths themselves. In
particular the initial choice of \(2m\) unrestricted coordinates
is paid for only once.

\subhead{Using independence}
Let \(F_s\) count the retained columns of scale \(s\) whose windows
fail the test. Let \(D_s\) be the maximum size of a subfamily of
these columns with both families of windows disjoint. The first
part of the proof gives \(F_s\le C_7^m s^2D_s\). For a deterministic
description satisfying disjointness, ignore all conditions except
that the indicated tests fail. The tests then depend on disjoint
sets of independent bits, and each has failure probability at most
\(e^{-c_4s}\) by Proposition~\ref{prop:test}. We have imposed no
conditioning on which descriptions were chosen. The union bound
and \eqref{eq:descriptions} give
\begin{equation}\label{eq:Ds}
       \Prob\{D_s\ge r\}\le
       \exp\{3mr\log(C_8 m s n/r)-c_4 s r\}.
\end{equation}
For \(r\ge n\exp(-c_4s/(12m))\) this is at most
\(\exp(-c_4sr/2)\) for all large \(m\), since
\(3m\log(C_8 m s)\le c_4s/4\) uniformly for \(s\ge m^4\).
Use the ceiling of this threshold for \(r\). Below it
\(D_s/n<\exp(-c_4s/(12m))\), and always \(D_s/n\le1\). Thus
\[
        \frac{\E D_s}{n}
         \le \exp(-c_4s/(12m))+\exp(-c_4s/2).
\]
Returning to the full collection and summing over scales gives
\[
 \frac1n\sum_{s\ge m^4}\E F_s\le\sum_{s\ge m^4} C_7^m s^2
       \left[\exp(-c_4s/(12m))+\exp(-c_4s/2)\right]=o(1).
\]
For example, half the exponent of the first term absorbs
\(m\log C_7+2\log s\) uniformly in this range, and the remaining
geometric sum is \(O(m e^{-c_4m^3/24})\).
\end{proof}

\section{Proof of the cut estimate}\label{sec:finish}

\begin{proof}[Proof of Theorem~\ref{thm:cut}]
Fix \(b,C>0\). We must show that the expected number of columns
\(i\) with \(N_i(Ct)\ge e^{bt}\) is \(o_*(n)\). Once the exceptional
columns of Section~\ref{sec:geometry} have been removed, each such
column will give an interval containing a high proportion of the
exceptional starts of Section~\ref{sec:tests}. We finish by covering
the columns with disjoint intervals of this kind.

\subhead{Choice of parameters}
Take \(\rho,\tau\) from Proposition~\ref{prop:price}. We need a
block length \(k\) large enough that \(gk\ge Ct\), and enough
alternatives \(m\) that \(\log m\ge128\eta gk\). At the same time
the threshold for a large column in \eqref{eq:large} must be below
\(e^{bt}\). To meet all three requirements choose
\[
                 0<\eta\le \frac{b}{1280(C+2)}
\]
and apply Theorem~\ref{thm:couple} on \(\band\) with \(0<g\le\tau\).
For positive integers \(t\) put
\[
 u=Ct,\qquad m=\lceil e^{bt/10}\rceil,\qquad
 k=\lceil (C+1)t/g\rceil,\qquad B_*=m^4.
\]
In particular \(g\) is fixed before \(k\) is chosen. Since \(g<1\),
\[
 u\le gk\le(C+2)t,\qquad \eta gk\le(\log m)/128,\qquad
 k=o(m^4),\qquad m(64m^4+1)<e^{bt}
\]
for all sufficiently large \(t\). These are the hypotheses of
Section~\ref{sec:tests}, and every column counted by \eqref{eq:cut}
is large in the sense of \eqref{eq:large}.

\subhead{Reduction to the selected windows}
First exclude columns within \(k\) of an endpoint of \(X\), and columns
at which either \(i\) or \(i-k\) is irregular at length \(k\).
The expected number excluded is \(o_*(n)\) by
Proposition~\ref{prop:price}. Every remaining column is interior.
Indeed \(n\in A_i\) would force an admissible path to use an empty
\(Y\) piece from \(i\) to \(i+k\), and \(0\in A_i\) would do the same
from \(i-k\) to \(i\). Both contradict Corollary~\ref{cor:band},
since \(f_a(\varnothing)=M(a,0)=0\).

By \eqref{eq:R}, columns with \(R_X(i)>B_*\) have expected count at
most \(C'(n+1)e^{-cB_*}\). For large columns the chosen scale is at
most \(n/(32m)\) by \eqref{eq:scale}. Thus at most \(n/(32m)+1\)
further columns can lack room for their forward \(X\) window.
Equation~\eqref{eq:discard} and Proposition~\ref{prop:adapt}
remove another \(o_*(n)\) columns in expectation. At every remaining
large column \(i\), the selected windows pass and support the paths
of Lemma~\ref{lem:pass}. Hence at least half the positions of
\([i,i+s(i))\) belong to \(\mathcal E\).

\subhead{Covering the remaining columns}
Let \(S\) be the set of remaining large columns. Repeatedly take
the leftmost uncovered \(i\in S\) and select \([i,i+s(i))\) until
all of \(S\) is covered. The selected intervals are disjoint, so
\eqref{eq:dense} gives
\[
 |S|\le\sum_{J\ \text{selected}}|J|
 \le 2\sum_{J\ \text{selected}}|\mathcal E\cap J|\le 2|\mathcal E|.
\]
By \eqref{eq:exception}, \(\E|S|=o_*(n)\). Including the excluded
columns, we obtain
\[
 \Prob\{N_I(Ct)\ge e^{bt}\}
 =\frac{1}{n+1}\E\big|\{0\le i\le n:N_i(Ct)\ge e^{bt}\}\big|
 =\ok .
\]
This proves Theorem~\ref{thm:cut} and, by Section~\ref{sec:zero},
Theorem~\ref{thm:main}.
\end{proof}

\section*{Use of artificial intelligence and formalisation}
GPT 6.3 Astra Pro discovered the proof autonomously in response to
my request for a non-computational proof of the conjecture.
I used GPT 6.3 Astra Max to check the argument. The manuscript was
generated entirely by AI, with human guidance on clarity and exposition.

GPT 6.3 Astra in persistent mode autonomously produced a Lean
formalisation of the cut estimate and the bounds
\(cn\le\Var L_n\le n/4\) for all sufficiently large \(n\).
See \url{https://github.com/DengTianle/waterman-lcs}
(\href{https://github.com/DengTianle/waterman-lcs/tree/dbd65413f7547ef258cbbdb6c93a5a000de654cc}{commit \texttt{dbd6541}}),
in particular \texttt{Waterman.cut\_estimate} and
\texttt{Waterman.waterman\_independent}.

\section*{Acknowledgments}
I thank Professor Matteo Mucciconi for introducing this interesting conjecture in class.

\end{document}